\documentclass[11pt,a4paper]{article}
\usepackage{needspace,pict2e}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{newtxtext.sty}{%
  \IfFileExists{newtxmath.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}%
}{\usepackage{txfonts}}
\usepackage{microtype,booktabs,xcolor}
\usepackage[left=29mm,right=29mm,top=28mm,bottom=29mm,
  headheight=15pt,headsep=9mm]{geometry}
\usepackage{fancyhdr}
\definecolor{link}{HTML}{145855}
\usepackage[unicode,colorlinks,linkcolor=link,urlcolor=link,citecolor=link]{hyperref}
\hypersetup{pdftitle={The transverse class and limits of Teichmuller curves},
  pdfauthor={Chengdong Zhao},pdfsubject={Generated by GPT-6.3 Astra}}
\renewcommand{\subsectionmark}[1]{}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\htc}{\operatorname{ht}_c}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\dint}{\,\mathrm d}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\M}{\mathcal M}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\area}{c_{\rm area}}
\newcommand{\D}{\mathbb D}
\newcommand{\syst}{\operatorname{sys}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\TM}{T_{\M}}
\newcommand{\dst}{\delta_{\rm st}}
\newcommand{\dhor}{D_{\rm hor}}
\newcommand{\dred}{D_{\rm red}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-11mm}\bfseries The transverse class and limits of\\[2pt] Teichm\"uller curves}
\author{Promoted by Chengdong Zhao\\[1pt]\small Generated by GPT-6.3 Astra}
\date{\vspace{-5mm}}
\begin{document}
\maketitle
\vspace{-5mm}

\begin{abstract}
For an affine invariant manifold of holomorphic one-forms,
Kontsevich's transverse form extends by zero to a positive closed
current on the multi-scale compactification. With tautological
degree one, its Hodge and nodal pairings are the Lyapunov sum and
$4\pi^2$ times the area Siegel--Veech constant. The normalized
integration currents of equidistributing Teichm\"uller curves
converge to this current.
For double covers of elliptic curves with branch points moving
linearly in one parameter, a rational Chow class represents the
limit. We compute the error for each torsion orbit. On the normalized
image surface the strict transforms, scaled to tautological degree
one, have a limiting homology class. A normalized source cotangent
class represents it precisely when its zero collides at every
collision parameter and the collision sections satisfy a spacing
condition at the cusps. We give examples where the spacing condition
fails and the two Chow classes become equal after pushforward.
For a genus-three counterexample to the Hodge formula in
Conjecture~4.3 of Chen, M\"oller and Sauvaget, we show that
even the real span of all source cotangent classes misses the
transverse class.
\end{abstract}

\section{Introduction}

The Lyapunov sum and the area Siegel--Veech constant of a
Teichm\"uller curve can be read from line bundle degrees on its
completion. For a connected component of a stratum, Kontsevich
and Zorich described a measure transverse to the Teichm\"uller disks
\cite[Sections~7--8]{KZ97pre}. For the formulation on orbit closures
see \cite[Section~4.2, (38)]{CMZ}. To obtain intersection numbers
one needs to understand this measure at the boundary.
In Problem~3.12 of \cite{CM}, Chen and Mullane ask whether the transverse
class can be recovered from large-degree Teichm\"uller curves.
They also ask about an intersection formula using cotangent
lines at selected zeros. We prove the limiting statement under
equidistribution. On a surface of elliptic double covers, we
identify the limiting curve class in terms of torsion sections.
The source cotangent lines use only the sections along which the
corresponding zeros collide. This difference can persist even
after taking arbitrary real linear combinations.

Let $\HH(\mu)$ be a stratum of holomorphic one-forms in genus $g\ge2$,
with the zeros labelled, of positive orders $\mu=(m_1,\ldots,m_n)$.
Let $\M$ be an affine invariant manifold in the stratum. It is algebraic by \cite[Theorem~1.1]{Filip}. We use the
cone convention and denote the affine probability on its area-one
locus by $\nu_{\M}$. Write $B$ for the smooth compact orbifold $\PP\Xi\mathcal M_{g,n}(\mu)$
of projectivized multi-scale differentials
\cite[Theorems~1.2--1.3]{BCGGM}. We first take
closures and test currents in this ambient space. The corresponding
current on the incidence variety compactification is its pushforward.
Set
\[
 h=c_1(\Ocal(-1))=-\xi,\qquad
 \lambda=c_1(\det\mathbb E),\qquad K(\M)=4\pi^2\area(\M).
\]
Here $\Ocal(-1)$ is the line spanned by the differential.
Our $\xi$ is the class of its dual as in \cite{CMS}, whereas
$\xi$ in \cite{Euler} denotes our $h$.
The bundle $\mathbb E$ is the Hodge bundle, and the area constant is for
area-one surfaces. Let $\psi_i$ be the pullback of the cotangent class
at the $i$-th mark on the stable pointed source. Let $L(\M)$ be the sum of the $g$ nonnegative
Lyapunov exponents of the Hodge bundle. Write $\dst$ for the pullback
of the total boundary of stable pointed curves. In a family a node with
smoothing equation $xy=u^e$ contributes $e$ to this class.
We distinguish $\dst$ from the horizontal divisor $\dhor$ and the
reduced total boundary $\dred$ of $B$.
Here $\dhor$ counts ambient horizontal boundary branches once,
and $\dred$ counts all ambient boundary branches once. On a
subvariety we restrict these Cartier classes with their intersection
multiplicities. We separately discuss the intrinsic reduced boundary.
For a reduced curve, the integration current and its $h$-degree
are always taken in the same convention. Passing from stack to
coarse degrees multiplies both by the generic stabilizer order.

Normalize the transverse form $\beta_{\M}$ so that wedging it with
the leafwise area of curvature $-4$ divided by $\pi$ gives the
projectivized probability. We give its local formula in
Section~\ref{sec:current}. The associated current on the open stratum
acts by integrating $\alpha\wedge\beta_{\M}$ for a test two-form
$\alpha$. On an immersed locus we sum over the local branches
with the multiplicities of the probability measure.
We test weak convergence of probabilities on bounded continuous
functions on the area-one stratum, and convergence of currents on
smooth two-forms on $B$.

\par\Needspace{12\baselineskip}
\begin{theorem}\label{th:current}
The extension by zero of $\beta_{\M}$ defines a positive closed current
$\TM$ of bidimension $(1,1)$ on $B$, without boundary mass. It satisfies
\begin{equation}\label{eq:pairs}
 \begin{gathered}
 \TM(h)=1,\qquad \TM(\lambda)=L(\M),\qquad
 \TM(\psi_i)=1/(m_i+1),\\
 \TM(\dst)=\TM(\dhor)=\TM(\dred)=K(\M),\qquad
 \TM(D)=0
 \end{gathered}
\end{equation}
for each vertical boundary divisor $D$.
If the invariant probabilities of Teichm\"uller curves $C_j$ converge
weakly to $\nu_{\M}$, then
\begin{equation}\label{eq:limit}
             \frac{[\overline C_j]}{h\cdot\overline C_j}
                 \ \longrightarrow\ \TM
\end{equation}
as currents on $B$. In particular the normalized degrees converge for
every rational Cartier divisor on $B$. If the $C_j$ lie in $\PP\M$,
the same holds for every rational Cartier divisor on the coarse
closure of $\PP\M$ in $B$.
\end{theorem}

In \eqref{eq:pairs} a class is evaluated on a smooth representative.
For a local equation $f$ of a vertical divisor the function
$\log|f|$ is locally integrable up to the boundary for the affine
probability. This is what gives the vanishing in
\eqref{eq:pairs}. Absence of mass on the boundary alone would give
no distinction between horizontal and vertical divisors.

The equidistribution hypothesis holds if the curves lie in $\PP\M$
and no proper affine invariant submanifold of $\M$ contains an infinite
subsequence \cite[Corollary~2.5]{EMM}. When $\dim_\C\M>2$ and the
linear equations in period coordinates are defined over $\Q$, we
obtain approximations by arithmetic curves of increasing degree. Degree growth alone
does not suffice. At the end of Section~\ref{sec:example} we give
a sequence in one connected component, with strictly increasing
$h$-degrees, for which the normalized nodal degrees alternate
between $14$ and $15$.

\smallskip\noindent\emph{An algebraic representative.}
Consider connected double covers of elliptic curves $E$ branched at
labelled points
\begin{equation}\label{eq:branch}
                     a_i z+t_i,\qquad 1\le i\le 2g-2,
\end{equation}
where $z$ varies in $E$, the $a_i$ are integers, at least two are
different, and the $t_i$ are torsion translations. Equal slopes have
distinct translations. The differential is pulled back from $E$.
We fix a connected choice of covering data as detailed in
Section~\ref{sec:surface}. Write $S$ for the coarse closure of the
projectivized image in $B$. The resulting locus has a one-dimensional relative
kernel and its projectivization is a surface.

\par\Needspace{24\baselineskip}
\begin{theorem}\label{th:ell}
For the family \eqref{eq:branch} fix a sufficiently divisible
even level $N$ as in Section~\ref{sec:surface}. There is a class
$\Gamma\in\CH_1(S)_{\Q}$ independent of compatible increases of
the level. It represents $\TM$ in homology after pushforward to
the coarse space of $B$. For each proper multiple $M$ of $N$ it
is the normalized sum over $E[M]\setminus E[N]$, with covering
multiplicities.
Every sequence of distinct Teichm\"uller curves in this family
satisfies \eqref{eq:limit}.

Let $C_t$ be the reduced image closure of
a torsion orbit at $z=t$ off the collision sections. For even
$\sum_i a_i$ use the fixed linear root defining the family. For odd
$\sum_i a_i$ choose any lift on its connected root cover. Put
$m=\ord(Nt)$. For every rational Cartier class $A$ on $S$,
\begin{equation}\label{eq:rate}
 \frac{A\cdot C_t}{h\cdot C_t}
  = A\cdot\Gamma+
   O_{N,q_N,A}\!\left(\frac{2^{\omega(m)}}{m^2}\right),
\end{equation}
where $\omega(m)$ counts distinct prime factors and $q_N$ is the
fixed source map. If $N\mid m$, then $[C_t]/(h\cdot C_t)=\Gamma$
in $\CH_1(S)_{\Q}$.
\end{theorem}

A Bernoulli polynomial gives the discrepancy on each component
of a singular fiber before pushforward. A single curve need not have
the class of the mean. Section~\ref{sec:example} gives a curve of
boundary ratio $243/16$ in a family with $K=15$.

\smallskip\noindent\emph{Cotangent lines at the zeros.}
Following \cite[(22)]{CM}, let $a$ be the complex dimension of
the image in absolute cohomology and $r$ the dimension of the
relative kernel. The intersection formula uses the product
$\xi^{a-2}\prod_{j=1}^r\psi_{i_j}$ to test a boundary divisor.
We also ask if this product, capped with the fundamental class,
represents the transverse class up to scale. We choose the zeros
using the relative path coordinates in \cite[Section~4.4]{CMS}.
In our family $a=2$ and $r=1$.
For a boundary class $D$ the prediction for $K$ becomes
\begin{equation}\label{eq:prediction}
            K_i(D)=\frac{\psi_i\cdot D}{\psi_i\cdot h}.
\end{equation}
These intersections are taken on the surface. We use the cotangent
lines at the source zeros, as in Chen--M\"oller--Sauvaget
\cite[Conjecture~4.3]{CMS}.

\begin{theorem}\label{th:counter}
Let $U,V$ be a basis of $E[3]$ with fixed Weil pairing. Take branch
values $0,U,z,z+V$ and the square root with sum coordinate
$R=z-U-V$. The resulting locus in $\HH(1^4)$ has $K=14$.
For each zero the three ambient boundary quotients are
\[
     K_i(\dhor)=15,\qquad K_i(\dred)=16,\qquad K_i(\dst)=17.
\]
For the intrinsic reduced boundary of the normalized multi-scale
locus the ratio is $5$ on the coarse surface and $9/2$ on
the stack.
On the incidence variety closure one has
$\lambda\psi_i/(h\psi_i)=2$ for every $i$, whereas $L=5/3$.
Even in real homology on the ambient incidence variety compactification,
the transverse class is outside the span of the pushforwards of
$\psi_i\cap[S]$.
\end{theorem}

The values $K=14$, $K_i(\dst)=17$ and the Hodge quotient $2$
are the equality case at the lower bound of
\cite[Proposition~7.3]{RP}. Indeed the two points in that
criterion are $-U-V$ and $2U+V$, a basis of $E[3]$.
We compute these values directly below to compare curve classes
and the multiplicities of individual boundary branches. The
discrepancy $2\ne 5/3$ contradicts \cite[Conjecture~4.3, (39)]{CMS}
independently of the boundary convention. The formula in \cite{CMS} uses
the incidence variety closure. Chen and Mullane \cite[(22)]{CM}
use the boundary of the multi-scale compactification of the locus.
Counting its intrinsic reduced branches once gives $5$ on the
normalized coarse surface and $9/2$ on the normalized stack, both
different from $14$. The three ambient calculations record the effect
of other boundary conventions. Throughout, the choice of endpoint
follows \cite[Section~4.4]{CMS}. Here the relative kernel is generated by the displacement
$(0,0,1,1)$ modulo common translation. A path to a reference zero
in the other pair evaluates to $\pm1$ on this generator. Its
differential therefore spans the dual of the relative kernel.
Even for a fixed reference zero both admissible choices fail. Our limit theorem addresses the
large-degree question in Problem~3.12 under equidistribution.
We leave open the principal boundary recursion and the rationality
question for general affine invariant manifolds.

The cotangent line at a source zero records the parameter values
at which it collides with another zero. Several disjoint groups may
collide at the same parameter. By Proposition~\ref{test}, the chosen
zero must belong to one such group at each collision parameter. In genus four we give
a zero that meets this condition but gives the wrong Hodge quotient.

For zeros meeting this condition we obtain a criterion on
the normalization of the surface. The collision sections mark components
of the polygon at each cusp. The normalized cotangent class gives
the transverse class precisely when the proportion of sections at
each marked component equals half the sum of the two adjacent
gap lengths, measured in turns. Theorem~\ref{normal} detects the
discrepancy by a single ample divisor. On the image surface the
criterion remains sufficient, but different boundary branches can
have the same image. Proposition~\ref{glue} exhibits this cancellation
for every odd torsion order at least five.

\smallskip\noindent\emph{Background and method.}
On the open stratum our construction is a measured foliation
current in the sense of Ruelle--Sullivan \cite[pp.~319--320]{RS}.
Bainbridge \cite[Theorems~8.1 and 10.1]{BainF} constructed the closed
current of a measured Teichm\"uller foliation and computed boundary
pairings on compactified eigenform surfaces in genus two.
For intersection formulas for area constants of entire Abelian strata
see \cite[Theorem~1.4]{CMSZ}, and for the refinement to connected
components see \cite[Theorem~3.2]{vIS}. Their boundary insertion is
the nonseparating divisor $\delta_0$.
Chen, M\"oller and Zagier \cite[Theorem~4.3 and Section~5]{CMZ}
identified the transverse class on pointed elliptic curves. Their
insertions on Hurwitz spaces come from the target. Our four-pointed
targets in Theorem~\ref{th:counter} lie on a surface in the
four-dimensional space $\mathcal M_{1,4}$. We return to their
two-pointed targets after the isogeny in Section~\ref{sec:example}. For cotangent degrees on closed
orbits see \cite[Proposition~4.8]{ChMo}, and for degree averages of
square-tiled surfaces see \cite[Appendix~A]{ChenST}.
Continuity of the Lyapunov sum was recorded in
\cite[Remark~1.10]{MMY}, crediting Eskin. Bonatti, Eskin and Wilkinson
\cite[Theorem~2.8]{BEW} proved continuity of the full Lyapunov
spectrum for affine measures. Dozier
\cite[Theorem~1.1 and Remark~1.1]{Dozier} proved continuity of
Siegel--Veech constants under weak convergence of ergodic invariant
probabilities to an ergodic probability. For curvature powers of
the area metric see \cite[Theorem~1.4]{CoMZ} and
\cite[Theorem~1.1]{Ngu}. Chen, Goujard and M\"oller
\cite[Theorem~1.1 and Corollary~1.2]{CGM} obtained intersection formulas when there is no
relative direction. Our proof uses the real
multi-scale space of Bainbridge, Chen, Gendron, Grushevsky and
M\"oller \cite[Theorem~1.4]{BCGGM}. Compactness there gives one chart
radius for all disks. Holomorphicity then bounds the restriction of
every smooth test form. This is the step that passes from probabilities
to currents on the compactification.

For the arithmetic calculation we use modular fibers as in
Eskin--Masur--Schmoll \cite[Section~3.1]{EMS} and Schmoll
\cite{Schmoll,SchmollMod}. The quadratic correction on a singular
fiber occurs in the extension of the Jacobi line studied by
Burgos Gil, Kramer and K\"uhn \cite{BKK}. We keep track of the
individual division points in order to separate their orbits.

The elliptic double covers, the comparison of source and target
cotangent lines, and the cusp monodromy calculation are treated
in \cite[Sections~6--7]{RP}. In particular \cite[Theorem~1.4]{RP}
recovers the Hodge and stable nodal ratios using the target mark
$Nz$ on a common correspondence. The unpublished note
\emph{Level compatibility and a finite average of torsion curves}
suggested a finite average on the incidence variety closure.
Here we prove finiteness over the modular surface for the graph
with its multi-scale factor. This lets us compare cycles in the
rational Chow group, compute the contribution of one orbit and
distinguish a surface from its normalization.

Unpublished reports on earlier versions suggested the collision
test, the cubic expression \eqref{energy}, the normalization
criterion, the order-five example and the intrinsic stack calculation.
They also supplied the separating divisor in genus four.

\section{The transverse current}\label{sec:current}

For an area-one surface $x$ let $P(x)$ forget the phase. For
$z\in\D=\{|z|<1\}$ set
\[
 A_z(w)=\frac{w+z\bar w}{\sqrt{1-|z|^2}},\qquad
 f_x(z)=P(A_zx),\qquad
 \sigma=\frac{\ii\dd z\wedge\dd\bar z}{2\pi(1-|z|^2)^2}.
\]
In period coordinates $p$ the disk has projective expression
$[p+z\bar p]$, hence is holomorphic. Its parameter is a coordinate
on $\mathrm{SO}(2)\backslash\SL_2(\R)$.
With $\dd\dd^c=(\ii/2\pi)\partial\bar\partial$,
the Chern form of a metric with squared norm $H$ in a holomorphic
frame is $-\dd\dd^c\log H$. The area of $p+z\bar p$ is
$(1-|z|^2)$ times that of $p$. Thus the curvature on the disk of
the tautological line with the area metric is $\sigma$.

\subsection{A uniform bound on disks}

The restriction of a fixed smooth form to a disk near the boundary
could in principle be large compared with $\sigma$. To rule this out
we keep the phase of the differential until after applying $A_z$.

\begin{lemma}\label{lm:disk}
There is a finite collection of bounded orbifold charts on $B$ and
a number $r>0$ such that every $f_x$ on $|z|<r$ lifts to one of
these charts, in a relatively compact subchart. In these coordinates
all derivatives of any fixed order at the center are uniformly bounded.
In particular, for a smooth two-form $\alpha$ on $B$ the function
\begin{equation}\label{eq:eval}
                F_\alpha(x)=\left.\frac{f_x^*\alpha}{\sigma}\right|_0
\end{equation}
is bounded and continuous on the area-one stratum.
\end{lemma}
\begin{proof}
Let $K_0$ be the level-wise real blowup of the nonprojectivized
multi-scale space modulo positive real scaling. By
\cite[Theorems~1.4 and 15.1]{BCGGM} it is compact and carries
a continuous $\GL_2^+(\R)$ action, since the positive scalars are
central. The map forgetting the real data followed by projectivization
factors through $K_0$, by continuity from the dense open stratum.
Call this map $p_0:K_0\to B$ on underlying spaces.

The map $(x,z)\mapsto p_0(A_zx)$ is continuous. Cover $B$ by
relatively compact subcharts of bounded quotient charts. At each
$(x,0)$ the inverse image of a subchart contains a product neighborhood.
A finite subcover at $z=0$ gives the common radius. For an interior
center the Teichm\"uller disk carries the marked family, so is an
orbifold map. Pulling back the atlas of the chosen quotient chart
gives a finite group torsor on the disk, which is trivial there.
The lift is holomorphic. Cauchy's estimates prove the bounds.
Continuity on the open stratum follows from the period expression.
\end{proof}

For an invariant probability $\nu$ on the area-one stratum define
\begin{equation}\label{eq:T}
                       T_\nu(\alpha)=\int F_\alpha\,\dd\nu .
\end{equation}
Rotating $x$ rotates the disk parameter, so the integrand is
phase independent. The current is positive, of order zero, and of
bidimension $(1,1)$. Its trace measure for a smooth Hermitian metric
is the pushforward by $P$ of a bounded density relative to $\nu$.
In particular it puts no mass on the boundary.

\begin{lemma}\label{lm:closed}
The current $T_\nu$ is closed. Weak convergence of invariant
probabilities to a probability on the open stratum implies weak
convergence of the corresponding currents on $B$.
\end{lemma}
\begin{proof}
Let $X,Y$ be the infinitesimal action fields corresponding to
$w\mapsto\bar w$ and $w\mapsto\ii\bar w$. Their bracket generates
a rotation up to a constant. For a smooth one-form $\gamma$ on $B$
put $\theta=P^*\gamma$. Then
\[
 F_{\dd\gamma}=\pi\,\dd\theta(X,Y)
       =\pi\big(X(\theta(Y))-Y(\theta(X))\big),
\]
since $\theta$ kills rotations. Both functions differentiated here
and the indicated derivatives are bounded. Indeed on a fixed group
neighborhood of the identity write $g=kA_z$ smoothly, with $k$
a rotation. Along each orbit $P(gx)=f_x(z)$. Apply
Lemma~\ref{lm:disk} to derivatives up to order two, also for mixed
derivatives along products of two group elements. Differentiating
the invariance identity under the integral now gives zero for each
term. The convergence assertion follows from bounded continuity
in \eqref{eq:eval}.
\end{proof}

We explain the identification with the transverse form. On a local
period branch of complex dimension $d$ take a nonzero constant
holomorphic $d$-form $\Omega$ and write $A(p)$ for area. Let
$U=\iota_p\Omega$ and $V=\iota_{\bar p}U$, using the real structure
of the period subspace. On a local section of projectivization the
probability and transverse densities are
\[
 \dd\bar\nu_{\M}=c A^{-d}\ii^{(d-1)^2}U\wedge\bar U,\qquad
 \beta_{\M}=2\pi c A^{-d}\ii^{(d-2)^2} V\wedge\bar V .
\]
The first formula follows by integrating Lebesgue measure radially
to area one and dividing out the phase. In the second, $\bar p$ is
the tangent to the disk modulo $p$. Evaluating on a basis starting
with that tangent gives
$\alpha\wedge\beta_{\M}=F_\alpha\,\dd\bar\nu_{\M}$.
This also proves independence of the local section. In these
expressions $c$ includes the branch weight and the normalization of
probability. Thus $T_{\nu_{\M}}=\TM$ is the extension asserted in
Theorem~\ref{th:current}.

\subsection{Curvature and vertical divisors}

We will compare a smooth metric on a line bundle with a metric
natural on the disks. We need only integrability of the logarithm of
their ratio.

\begin{lemma}\label{lm:green}
Let $u$ be a real function on the open projectivized stratum, smooth
along the disks. Suppose $u\circ P\in L^1(\nu)$ and the function
$G(x)=(\dd\dd^c(u\circ f_x)/\sigma)(0)$ is measurable and bounded.
Then $\int G\,\dd\nu=0$.
\end{lemma}
\begin{proof}
At $z$ the curvature quotient equals $G(A_zx)$ by invariance of the
disk metric under recentering. For $0<b<1$ the disk Green formula gives
\[
 \int_0^{2\pi}u(f_x(be^{\ii\theta}))\,\frac{\dd\theta}{2\pi}
     -u(P(x))
  =2\int_{|z|<b}\log(b/|z|)\, G(A_zx)\,\sigma .
\]
Integrate in $x$. Invariance and the two bounds justify Fubini and
make the left side zero. The right side is a strictly positive finite
constant times $\int G\,\dd\nu$.
\end{proof}

Write $\syst(x)$ for the shortest saddle connection on $x$. For the
affine probability the saddle connection Siegel--Veech estimate gives
$\nu_{\M}\{\syst<\epsilon\}=O_{\M}(\epsilon^2)$
\cite[Remark~1.1]{AMY}. Hence $\log^+(1/\syst)$ is integrable.
We recall why this function controls both kinds of metric comparison.

\begin{lemma}\label{lm:log}
The logarithms of the ratios of the Hodge to smooth squared metrics
on $\Ocal(-1)$ and $\det\mathbb E$ are integrable for $\nu_{\M}$.
For each vertical divisor $D$ the logarithm of the norm of its
defining section in a smooth metric is also integrable.
\end{lemma}
\begin{proof}
First, a simple closed curve essential and nonperipheral in the marked
surface has flat length at least $\syst$. If it stays essential after
forgetting the zeros, a shortest representative in the closed surface
is a chain of saddle connections or a closed geodesic in a cylinder.
The cylinder has a boundary made of saddle connections. If it bounds
a disk in the closed surface, the disk contains at least two zeros.
Lift the disk to the complete simply connected Euclidean cone surface
of nonpositive curvature. The ball of radius half the boundary length
about a boundary point contains the whole lifted boundary, hence also
the disk. Indeed each geodesic from that point to an interior point
extends as a minimizing ray until it leaves the disk, since cone angles
are at least $2\pi$. The distance between two lifted zeros is at most
the boundary length, and a joining geodesic contains a saddle connection.

In a stable plumbing chart with equations $uv=q_j$, a differential
of smooth reference norm one has the form $f(u,v)\,\dd u/u$ on a
neck, with uniformly bounded coefficient on a smaller chart. This
follows by using a holomorphic frame of the stable Hodge bundle.
Integration gives
\[
 c\le \|\omega\|_{\rm Hod}^2
       \le C\left(1+\sum_j\log(1/|q_j|)\right)
\]
for all such differentials. The lower bound follows by taking a
convergent subsequence in the reference unit sphere. A nonzero stable
limit is nonzero on some thick piece. For the area-one differential
of the surface, the circles in a plumbing annulus have length at
least $\syst$. Cauchy--Schwarz on each circle, followed by radial
integration, gives
\[
                 \syst^2\log(\epsilon^2/|q_j|)\le 2\pi
\]
on the annulus $|q_j|/\epsilon<|u|<\epsilon$. These estimates bound
the absolute logarithms for both the tautological subline and the
determinant by $C'(1+\log^+(1/\syst))$.

Now work near a point with levels $0,-1,\ldots,-l$, $l\ge1$.
On a local uniformizing chart choose a top normalization and simple
rescaling coordinates $t_{-1},\ldots,t_{-l}$. On compact smooth
pieces of the bottom level the top differential is the rescaled
bottom differential times
\[
                       \prod_{j=1}^l t_{-j}^{b_j}
\]
up to a holomorphic unit, where the $b_j$ are positive integers
\cite[Definition~11.2, (11.4) and Proposition~13.11]{BCGGM}.
There is an edge from the bottom level to a higher one. Take a
small fixed circle about this node on the bottom side, away from
all other special points. The rescaled form is uniformly bounded
on this circle. In the smoothing the circle is essential and
nonperipheral by stability. The top normalization has area bounded
below on a thick piece of level zero, so passage to area one gives
\[
                         \syst\le C\prod_{j=1}^l|t_{-j}|^{b_j}.
\]
On shrinking the chart all $|t_{-j}|<1$. This bounds each
$-\log|t_{-j}|$ by $C'+\log^+(1/\syst)$. A local equation for $D$
is a product of the corresponding coordinates up to a unit.
A finite covering proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:current}]
By Lemma~\ref{lm:closed} it remains to compute the pairings and
to normalize the closed orbits. For a vertical $D$, the logarithm
of the squared norm of its defining section has $\dd\dd^c$ equal
to the negative smooth curvature off $D$. Lemmas~\ref{lm:disk},
\ref{lm:green} and \ref{lm:log} therefore give $\TM(D)=0$.

For the tautological line the area curvature is $\sigma$ on each
disk. For the Hodge determinant the quotient of its Hodge curvature
by $\sigma$ is the bounded function $\Lambda$ of
\cite[(3.5) and (3.7)]{EKZ}. Indeed at the center the quotient is
$-\tfrac14\Delta\log\det H$ for a holomorphic frame with Gram matrix
$H$, using curvature $-4$. Its mean is $L(\M)$ by the
Kontsevich--Forni formula in the form \cite[(3.9)]{EKZ}.
See also \cite[Corollary~5.3]{Forni} for a stratum component.
If a finite level cover is used to realize the Hodge cocycle, take
an ergodic component of the uniform lift projecting to $\nu_{\M}$.
Almost every component does so by ergodicity downstairs. The pulled-back
cocycle has the same growth along the projected orbits.
The regularity hypothesis for the affine
probability in \cite{EKZ} holds by \cite[Theorem~1.3]{AMY}, since
two short nonparallel cylinders give two short nonparallel boundary
saddle connections. The affine measure is ergodic for the diagonal
flow by the Mautner argument. A diagonal-invariant vector is fixed
by both contracting horospherical groups and hence by $\SL_2(\R)$.
Apply Lemma~\ref{lm:green} to the two logarithmic metric ratios.
Their disk Laplacians are bounded by the curvature estimates and
Lemma~\ref{lm:disk}. This replaces the Hodge metrics by smooth
ones, proving the first two equalities of \eqref{eq:pairs}.

For the remaining pairings we work modulo vertical divisor classes
on $B$. Let $\pi$ be the stable family, $S_i$ its sections and $W$
the relative dualizing class. Away from vertical divisors the
universal one-form is nonzero on each component, with nonzero
residues at horizontal nodes. In a dualizing frame it is a unit at
these nodes. Consequently
\[
 W=\pi^*h+\sum_i m_i S_i
\]
there. Restricting to the sections and squaring and pushing forward,
using $S_i|_{S_i}=-\psi_i$, gives
\[
 (m_i+1)\psi_i\equiv h,\qquad
 \pi_*W^2\equiv 2h\sum_i m_i-\sum_i m_i^2\psi_i
      \equiv 12\kappa_\mu h,\qquad
 \kappa_\mu=\frac1{12}\sum_i\frac{m_i(m_i+2)}{m_i+1}.
\]
Localization justifies the congruences. For the full cotangent
relation, including the vertical terms, see \cite[Proposition~8.2]{Euler},
where the tautological class denoted by $\xi$ is our $h$. Mumford's relation
$\pi_*W^2=12\lambda-\dst$ uses the dualizing bundle without the
sections \cite{Mum,AC}. Thus by \cite[Theorem~1]{EKZ},
\[
              \TM(\dst)=12(L(\M)-\kappa_\mu)=K(\M).
\]
Horizontal nodes have ordinary smoothing coordinates, so $\dst$,
$\dhor$ and $\dred$ agree modulo vertical classes
\cite[Lemma~6.4]{CCM}. This proves \eqref{eq:pairs}.

For a closed orbit with projected curve $C$, Haar disintegration
in \eqref{eq:T} gives integration over $C$ divided by its
$\sigma$-area. A covering degree and the generic stabilizer occur
in both integrals and cancel. The completion adds finitely many
points of zero two-dimensional mass. Pairing with $h$ shows that
the normalizing factor for the integration current of the reduced
curve is $h\cdot\overline C$. Lemma~\ref{lm:closed} gives \eqref{eq:limit}.

Suppose now that the curves are contained in $\PP\M$. On its coarse
closure take a Cartier multiple of the divisor in question. A metric
on the resulting line bundle may be given by smooth local weights
in local embeddings of the ambient coarse space, using a partition
of unity. On a coarse curve pull these weights directly to its
normalization. Their curvatures agree on overlaps since the change
of frame is a holomorphic unit. No lift of the normalized curve to
the stack is needed. For an ambient test form, extend each local
weight smoothly in the embedding and pull it back to an orbifold
chart. The resulting curvatures have the same pullback along every
disk in the locus on the overlaps, since the transition functions
are holomorphic units there. Patch the curvature forms with a smooth
ambient partition of unity. This gives a smooth two-form on $B$
whose restriction along the smooth open orbit computes the
curvature of the pulled-back weights. These weights are smooth
on the coarse normalization, so omitting finitely many points does
not change the integral. It equals the degree of the multiple as
in the computation for $h$.
Its value under $\TM$ is independent
of the metric. Indeed the logarithmic metric ratio extends by
patching to a smooth function $\widetilde u$ on $B$, and closedness
applied to $\dd^c\widetilde u$ gives $\TM(\dd\dd^c\widetilde u)=0$.
Dividing by the multiple gives the assertion.
\end{proof}

\smallskip\noindent\emph{Equidistribution with labels.}
We apply the compactness and support theorem of Eskin, Mirzakhani
and Mohammadi \cite[Theorem~2.3]{EMM} in its labelled formulation
\cite[Section~2.2, Theorem~2.6]{BEW}. In this formulation all
isomorphisms preserve the labels. From any subsequence of the
closed-orbit probabilities one can extract a further subsequence
converging to the affine probability of the smallest affine invariant
manifold containing its tail. If the curves lie in $\PP\M$ and no
proper affine invariant submanifold of $\M$ contains a subsequence,
this manifold is $\M$. Since the limit has mass one, compactly
supported cutoffs give convergence against bounded continuous functions.

If $\M$ is defined over $\Q$ and $\dim_{\C}\M>2$, take
area-normalized square-tiled surfaces approaching a point with dense
orbit. Such approximations exist by rational approximation
in period coordinates, followed by scaling. A closed invariant subset
containing a subsequence contains the limiting orbit and thus all
of $\M$. The curves therefore equidistribute. Their least tile
numbers tend to infinity since bounded tile number allows only
finitely many permutation pairs and labellings up to the normalization.

For every limit in \eqref{eq:limit} with $\dim_{\C}\M>2$, the
$h$-degrees also tend to infinity. If they
were bounded along a subsequence, the degrees of the image curves
in a projective embedding of the coarse incidence variety
compactification would be bounded as well. Indeed apply
\eqref{eq:limit} to the pullback of the hyperplane class. In the orbifold convention
the additional stabilizer orders are bounded by the chart group
orders in a finite atlas. By
compactness of the Chow variety pass to a limit effective cycle
of dimension one. Every open set whose closure misses this cycle
eventually misses the image curves, by closedness of the universal
incidence correspondence. This contradicts weak convergence of the
probabilities, since the projected affine probability has full support
on a locus of dimension at least two and the map is an isomorphism
on the open stratum.

\section{The elliptic surface}\label{sec:surface}

We now construct a cycle representing the transverse class for
\eqref{eq:branch}. A reason to work first with the marked elliptic
target is that collisions then occur along disjoint torsion sections.
The main geometric point is to check that the compactified source
map does not require additional blowups at the cusps.

\subsection{The cover and its parameters}

We recall the parametrization of \cite[Section~6.1]{RP}.
Write $b=2g-2$, $s=\sum_i a_i$, and $t_*=\sum_i t_i$. Fix a full
level and a Weil pairing defining the translations. The root line
of the cover has degree $b/2$. Identify its Picard variety with $E$
by the sum of the points of a divisor. Its coordinate $R$ satisfies
\begin{equation}\label{roots}
                            2R=sz+t_* .
\end{equation}
Indeed the negative eigensheaf of the covering involution in the
direct image of the structure sheaf is the inverse of this line.
Multiplication on that summand is the branch section. Conversely
these data give a connected double cover, since there is ramification.
Each branch point lifts to a simple zero of the pulled-back differential.

Take an even multiple $N\ge4$ of the initial level containing all
halves of $t_*$ and all solutions of
\[
                 (a_i-a_j)z=t_j-t_i,\qquad a_i\ne a_j .
\]
Such a level exists since all the translations are torsion. Call
the set of collision parameters $\mathcal T\subseteq E[N]$.
Fix $2\rho=t_*$. For even $s$ choose a linear root
$R=(s/2)z+\rho$ over a component under consideration. For odd $s$
use the whole root cover. It remains connected after any increase of
level, by the parametrization
\begin{equation}\label{odd}
           z=2w,\qquad R=sw+\rho,\qquad
           w=R-\rho-\tfrac{s-1}{2}z .
\end{equation}
Removing finitely many points from a smooth elliptic fiber leaves
it connected. Put $d_R=1$ or $4$ respectively. In the even case
changing a frame by monodromy at the initial level may permute the
linear roots. We keep compatible choices throughout.

\begin{lemma}\label{family}
Over distinct branch values the cone of source differentials is
an affine invariant manifold with $(a,r)=(2,1)$. Its projectivization
is a surface with generically finite parametrization. A point
generates a Teichm\"uller curve precisely when $z$ is torsion.
\end{lemma}
\begin{proof}
In a lattice basis $e_1,e_2$ for $E$, let $Z$ be a lift of $z$.
Absolute periods of the cover generate the full target lattice.
To see surjectivity, modify any loop with nontrivial monodromy by a
based loop around one branch point. This preserves the torus
homology class and closes the lift. A relative period from
zero $j$ to zero $i$ has the form $(a_i-a_j)Z$ plus a fixed rational combination
of $e_1,e_2$ in a marked chart. The three parameters are recovered
locally from two absolute periods and a relative period with nonzero
slope difference. Varying them gives an open set in the resulting
three-dimensional complex linear subspace, defined over $\Q$.
The real linear action preserves these data and the chosen root
component by continuity.

The torus and the covering map up to translation are recovered
from the absolute lattice and integration of the form. There are
only finitely many full level frames and choices of $z$ from one nonconstant
branch difference. We detail closedness within the stratum. For a
convergent sequence of area-one forms the target lattices have
covolume $1/2$. A shortest primitive lattice vector lifts, on a
regular parallel circle, to a closed curve of length at most twice
its length and with nonzero period. Such lengths have a common
positive lower bound near a smooth limit, by transporting a flat
triangulation with bounded distortion. Pass to converging lattice
bases. The coordinates in these bases of the periods along a
fixed basis of absolute homology are bounded integers, hence constant
along a subsequence. Integration on
the limit gives a map of degree two by the area identity. Two simple
zeros cannot have the same image, since both have local degree two.
The level data and $z$ have limits after passage to a subsequence,
and the finite root choices persist over distinct branch values.
This proves closedness and shows that the local branches above
describe the whole image.

For completeness, before mapping to the stratum the invariant
probability is Haar measure on area-normalized framed lattices with
uniform flat area for $z$, or for $w$ in \eqref{odd}. The measure is ergodic. An invariant function on this suspension
descends to a function on the parameter torus invariant under the
principal congruence subgroup. Every nonzero Fourier frequency has
infinite orbit under its two integral shears, so an invariant
square-integrable function is constant. Its pushforward is an
ergodic invariant probability with full support on the image.

The parameter space may present the same branch several times.
For example, with branch values $0,4z$ and root $2z$, translation
of $z$ by any point of $E[2]$ preserves all the data. To identify
the affine measure, take a marked period chart and write $W_i$
for fixed path periods from label $1$ to $i$. Put $d_i=a_i-a_1$
and choose $d_j\ne0$. At a common point choose the same lattice
basis from absolute periods for all presentations. The integral
coefficients of each absolute period in this lattice are unique,
as are the rational coefficients of
\[
                     W_i-(d_i/d_j)W_j
\]
in that basis. These coefficients are locally constant on each
presentation and determine its linear germ. Thus repeated
presentations give the same germ in the marked chart. The
compactness argument above excludes additional sheets approaching
the center. After taking the reduced image in orbifold charts
we therefore have the immersion required in
\cite[Definition~1.1]{EMM}. Each presenting sheet has constant
Jacobian in period coordinates on the cone. Their densities add,
giving the normalized affine measure on the image.

If $z$ is torsion, multiplication on $E$ by a common denominator
puts every branch point over zero. The surface is square-tiled up
to a real linear change of coordinates, and the stabilizer has
finite index in the lattice group since there are only finitely
many covers with the given degree and one branch value.
Conversely the Veech group of a Teichm\"uller curve preserves the
absolute lattice and has finite covolume, hence has finite index
in $\SL_2(\Z)$ in a lattice basis. A subgroup of finite index
fixes the zeros and thus the relative periods modulo this lattice.
Powers of the two elementary shears force both coordinates of
each such period to be rational. One unequal pair of slopes now
gives torsion of $z$.
\end{proof}

\subsection{Extension at the cusps}

Let $Z_N\to X(N)$ be the regular semistable modular elliptic surface
with the fixed Weil pairing. Write $h_N$ for the pullback of the
elliptic Hodge class and $\ell_N$ for its degree on $X(N)$. At a
cusp $c$ the Tate parameter is $q=\epsilon^N$. Number the components
$F_{c,k}$ of its $N$-gon by $k\bmod N$, starting at the identity.
The $N^2$ sections $D_t$, $t\in E[N]$, have coordinates
$\zeta_N^j\epsilon^k$, so are disjoint and meet the smooth group
\cite[Section~2]{CC}. Each has normal line dual to the Hodge line.
Thus, with $\mathfrak C$ the cusp set,
\begin{equation}\label{sections}
  12\ell_N=N|\mathfrak C|,\qquad h_N^2=0,\qquad
  h_ND_t=\ell_N,\qquad D_tD_v=-\ell_N\mathbf{1}_{t=v}.
\end{equation}
The degree formula follows also from the modular discriminant.
The section and node calculations below refine the comparison on
the incidence variety closure in \cite[Lemma~6.2]{RP}.

Normalize $Z_N$ in the function field of the chosen root parameter.
Over the locus of distinct branch values let $\pi$ be the family
of smooth targets and $\mathcal B$ the branch divisor. Put
$L_0=\Ocal([R]+(g-2)[0])$. By \eqref{roots} the line
$A=L_0^{\otimes2}(-\mathcal B)$ is trivial on each fiber.
Cohomology and base change make $\pi_*A$ a line bundle and
$\pi^*\pi_*A\to A$ an isomorphism. A local frame gives the
double cover. Two frames differ by a unit and the covers become
isomorphic after adjoining its square root. The coarse map thus
descends.
On the open set away from cusps and the $N$-torsion sections, take
the graph recording the balanced admissible double cover, the
auxiliary two-pointed curve $(E,0,Nz)$ and the projective source
in $B$. Take the normalization of its closure over that root model,
on coarse spaces. The admissible factor is proper and quasi-finite over the
stable pointed targets by \cite[Corollary~3.0.5 and Theorem~4.3.2]{ACV}
for the group of order two. The other moduli factors are proper
as well. This gives a proper correspondence
\begin{equation}\label{graph}
        Z_N\xleftarrow{\ p_N\ }G_N\xrightarrow{\ q_N\ } S .
\end{equation}
We use the coarse degrees throughout and interpret
rational line classes by descending powers. Ambient boundary
multiplicities are computed in stack charts before descent. In particular, a ratio
of graph integrals with stack degrees is unchanged, since the same
generic stabilizer factor occurs in both integrals.

For $t\in\mathcal T$ let $\mathcal P_t$ consist of the maximal groups
of coincident labels of size at least two. Put
$\mathcal T_i=\{t\in\mathcal T:i\in I\text{ for some } I\in\mathcal P_t\}$. Let $\tau,\tau'$ be the two maps
to the original and auxiliary pointed targets.

\par\Needspace{12\baselineskip}
\begin{proposition}\label{extension}
The map $p_N$ is finite flat of degree $d_R$. In rational line classes,
\begin{equation}\label{source}
 \begin{aligned}
 q_N^*h&=p_N^*h_N,\\
 2q_N^*\psi_i&=\tau^*\psi_i^E
       =p_N^*\Big(h_N+\sum_{t\in\mathcal T_i}D_t\Big),\\
 (\tau')^*\psi_2&=p_N^*\Big(h_N+\sum_{t\in E[N]}D_t\Big).
 \end{aligned}
\end{equation}
In particular $G_N=Z_N$ for a fixed linear root.
\end{proposition}
\begin{proof}
We first determine the possible limits over a fixed point of
$Z_N$. For the multi-scale source we must compare the rates at
which different groups of marks collide. Once finiteness is
established we compute the divisor classes at generic points of
curves.

Start on a test disk with the specified cover at
the generic point, its projective source differential and the auxiliary
target. Properness gives extensions after a common finite base change.
Their coarse maps agree with those on the graph by separatedness.
The marked admissible source is stable. On the normalization of each
component the log canonical degree, counting marks and branches of
nodes, is its covering degree times the positive degree downstairs.

After a further finite extension if necessary, identify the pointed
targets with the explicit stable models below and the two marked
source curves with one another at the generic point. These identifications
extend because the diagonals of the stable pointed moduli stacks are
finite. The admissible pullback of a generator on the elliptic
target is nonzero on the central core. At a node, logarithmic
pullback multiplies the two opposite residues by the same local
degree. Thus the pullback spans a line subbundle of the source
Hodge bundle. Its projectivization agrees with the top line on
the whole disk by separatedness. Local generators of the two
lines differ by a unit. In computing orders we divide by the
ramification index of the full base change.

\smallskip\noindent\emph{Pointed targets.}
At a cusp let
$e$ be the order of $\epsilon$. After absorbing a unit we can write
$\epsilon=\eta^e$ and use the regular $Ne$-gon. Every section lands in
its smooth locus by the local equation $xy=\eta$. The torsion sections
remain distinct at component indices divisible by $e$. If
$d=|a_i-a_j|>0$, then $d\mid N$, since the differences of the $d^2$
solutions of the collision equation give $E[d]$. Multiplication by
$d$ on the special smooth group has kernel of order $d^2$, with $d$
components and $d$ points on each. Thus the old solutions exhaust
all special collisions. Equal slopes cannot collide. The same
conclusion holds over a smooth target.

When the disk meets $D_t$, put $v=z-t$ in an additive coordinate
from the invariant differential near the identity and let
$e_t=\ord_\eta v$. In a colliding group the displacements from a
common center are $a_i v$ with distinct coefficients. After $e_t$
blowups, the marks separate on the last component. The intervening
unmarked bridges contract to give one tail attachment of thickness
$e_t$. Separate groups have different centers. On the polygon
all other contractions remove unmarked bridges and create no tails.
An attachment counts as a special point even if all labels move onto
one tail.

For the auxiliary target the marks are $0,Nz$. Their collision
parameters are all of $E[N]$, and the same local argument uses
displacements $0,Nv$.

\smallskip\noindent\emph{Possible contracted curves.}
Fix a point of $Z_N$. We show directly that both pointed targets
have only finitely many limits over this point. In the smooth group,
the limiting positions and the positions on each tail are fixed by
the preceding calculation. This applies also to the smooth locus
of a polygon. Consider instead a node between components $k$ and
$k+1$ of a polygon. A disk through the node places $z$ at a height
$y$ strictly between $k/N$ and $(k+1)/N$ after base change.
Here height is the valuation of the Tate coordinate divided by
the valuation of $q$.

Let $b_i$ denote the height of $t_i$. The cyclic order of the
heights $a_i y+b_i$ modulo one is constant in this interval.
Indeed equality for unequal slopes would give a collision height,
since the equation in the other Betti coordinate is solvable by
divisibility of $\R/\Z$. Every such height lies in the old grid.
At equal heights the slopes must therefore be equal. On their
common component the multiplicative coordinates of these marks
have fixed ratios given by the torsion differences. After contraction
of unmarked bridges, a component with two nodal branches is determined
by these ratios, since its coordinate is free up to multiplication.
This fixes the marked polygon. The auxiliary heights $0,Ny$ are
distinct throughout the interval, so the same argument applies there.

Every point of the closed graph is a specialization along a disk
with generic point in the open graph, by taking a curve through
the point and normalizing it. The finite sets of possible limits
above therefore show that both target maps are constant on any
integral curve contracted by $p_N$.
There are only finitely many balanced covers of the first fixed
target \cite[Corollary~3.0.5 and Theorem~4.3.2]{ACV}.
The compactified root parameter is finite over $Z_N$ as well.

It remains to check the multi-scale factor. A stable differential
alone need not determine this factor. Here every possible limit is
obtained along a disk meeting the open graph. The source over the
elliptic core has nonzero differential on every component. If there
are tails, use the \emph{same} displacement $v$ for all groups.
For each group $I$ the moving center $P_I=a_i t+t_i$ is independent
of $i\in I$. Take local additive coordinates $x$ at these centers
from one invariant differential. On the last component use
$u=(x-x(P_I))/v$. The marked positions are the $a_i$ since
$x(a_i z+t_i)-x(P_I)=a_i v$, and $\dd_{\rm rel}x/v=\dd_{\rm rel}u$.
Thus the same rescaling gives $\dd u$ on compact smooth pieces of
every tail. Translations
of this coordinate do not change $\dd u$. This description is
intrinsic up to the common scale since the difference of any two labelled
positions on a tail fixes its affine scale by the difference of their
slopes. It also fixes it when there are only two marks. The same
coordinate computation works in the smooth group of a polygon.
A disk through a polygon node cannot also meet an old section,
since those sections avoid all nodes.

On the source components above the tails, division by $v$ thus gives
the pullbacks of these specified nonzero differentials, first away
from special points by convergence of the admissible maps and then
as meromorphic forms. At a general smooth point of each component
the pullback of $\dd u$ is nonzero. Thus the order of the top
differential along every such component is exactly $\ord_\eta v$.
To read off the levels, write $\omega^0$
for the top representative and $\omega^{-l}$ for the representative
nonzero at the generic point of a component on level $-l$.
In the comparison of \cite[Definition~11.2(1)]{BCGGM}, the order of
$\omega^0$ there is the sum of the orders of the $l$ intervening
rescalings. Each summand is strictly positive. The orders are zero
on every component over the core and $e_t$ over every tail, so
there is just one lower level. Moreover, on the general fiber the
top representative and the admissible pullback differ by a single
unit on the disk as shown above. Dividing by $v$ therefore fixes
all tail forms up to one common scalar. The horizontal smoothing
orders at a cusp do not enter this comparison.

At a group of
size $j$ the ramification index $e'$ at the attachment is one for
even $j$ and two for odd $j$, by the product of the branch
monodromies. The orders upstairs are $e'-1$ and $-e'-1$, from the regular
form at the attachment on the core and the double pole of $\dd u$
at infinity. After the common base change the target node has
thickness $e_t$, so the source node has thickness $e_t/e'$.
Multiplying by its prong number $e'$ recovers $e_t$ for both
parities. If there are $o$ groups of odd size, there are at most $2^o$
choices of prong matching. Indeed a vertical node of prong number
two gives two choices and all others give one. If $\ell$ is the
least common multiple of the prong numbers, the level rotation
with parameter $r\in\C^*$ acts by $r^\ell$ on the lower scale and
with parameter $r^{\ell/e'}$ on each prong matching
\cite[Proposition~6.5, (6.12) and Definition~7.1]{BCGGM}.
Thus one common scalar leaves no continuous parameter. There are
no lower scales or prong choices when there are no tails.

These calculations leave finitely many points in every fiber of
the closed graph. Its normalization is finite over it. Thus $p_N$
is proper and quasi-finite, hence finite. The normal surface $G_N$ is Cohen--Macaulay and
$Z_N$ is smooth. At closed points the dimension formula is
$2=2+0$, so miracle flatness applies. It follows also that
$G_N$ is the original normalization in the root field, which is
$Z_N$ in degree one.

\smallskip\noindent\emph{Line bundles on the finite graph.}
For either target, forgetting down to one mark gives the same
map to the coarse one-pointed space as the modular projection.
Indeed the maps agree on the open family. Thus the rational Hodge
class is $p_N^*h_N$. The cotangent class at a mark is this Hodge class
plus the rational tails carrying the mark. Evaluation of the
invariant differential gives this relation, with order one along
each tail by the blowup at a general collision.
The nonseparating boundary pulls back from the one-pointed curve,
whose Hodge class is one twelfth of the cusp. Writing $\delta_E$
for the total nodal class of the stable pointed target, we obtain
\[
 \tau^*\delta_E=p_N^*\Big(12h_N+\sum_{t\in\mathcal T}
                    |\mathcal P_t|D_t\Big).
\]
The same calculation for $0,Nz$ gives $12h_N+\sum_{t\in E[N]}D_t$
before pullback. It gives the target cotangent formulas in
\eqref{source}. For clarity, a prime divisor on $G_N$ maps onto a curve of $Z_N$
by finiteness. Above a section $D_t$ its multiplicity in $p_N^*D_t$
is the order of $v$ on a transverse disk, after dividing out the
base change. For the original target at a collision this is the
thickness of each of the $|\mathcal P_t|$ attachments, only one
of which carries a given colliding mark. Above a generic polygon
component no tail occurs. These comparisons prove the tail identities
as divisors on the normal surface, with their full multiplicities.

\smallskip\noindent\emph{Source and root.}
On the admissible cover stack the logarithmic pullback used
above is a morphism
from the target Hodge line into the source Hodge bundle, nonzero
on every fiber. The projective line so obtained and the top line on the
multi-scale factor define two maps from $G_N$ to the coarse space of
the projectivized Hodge bundle of pointed source curves. They agree
on the open graph, hence everywhere. The same comparison applies
to the underlying pointed sources. At a ramification mark the
quadratic leading term of the cover identifies the target cotangent
line with the square of the source cotangent line. The finite inertia orders are bounded, so a common power kills
all stabilizer characters. In characteristic zero the coarse maps
of these Deligne--Mumford stacks with finite inertia are good
moduli maps. Descending these powers before pullback to the graph
proves \eqref{source} in the rational Picard
group \cite[Theorem~10.3]{Alper}.
\end{proof}

For example, take a basis $U,V$ of $E[3]$, level six, and the
eight branch values in three groups
\[
        (0,z,2z),\qquad (U,U+z,U+2z),\qquad (V,V+z).
\]
Here $s=7$, $2\rho=2V$, and all collision parameters lie in $E[6]$.
Choose the pairing and the basis so that at a cusp we have $U=\exp(2\pi\ii/3)$
and $V=q^{1/3}$. As $z$ tends to the zero section, the first two
groups collide at different points of one component and the
last on a different component. If the displacement has order $m$
after a common base change, the four vertical nodes have thicknesses
$m/2,m/2,m,m$ and prong numbers $2,2,1,1$. All three tails have scale
of order $m$, however fast the elliptic curve degenerates.

The level hypothesis matters even for the marked target.
Take $0,3z$ at level four, with $q=\eta^{12}$ and
$\epsilon=\eta^3$. Let $z$ have multiplicative representative
$Z=c\eta^4$, where $c\in\C^*$ and $c^3\ne1$. These arcs all meet
the same node between components one and two, since both
$Z/\epsilon$ and $\epsilon^2/Z$ tend to zero. But $3z$ is
represented by $Z^3/q=c^3$. After stabilization the two marks
on the nodal rational curve are $1,c^3$, with the branches at
$0,\infty$. Their ratio varies up to inversion. The graph recording
this pointed target has a positive-dimensional fiber at the node.

\subsection{A finite average}

For the correspondence \eqref{graph}, the auxiliary cotangent line
in \eqref{source} singles out the classes
\begin{equation}\label{eq:gamma}
 B_N=\frac{h_N+\sum_{t\in E[N]}D_t}{N^2},\qquad
 \Gamma_N=\frac{(q_N)_*(p_N^* B_N\cap[G_N])}{d_R\ell_N}
           \in\CH_1(S)_{\Q}.
\end{equation}
We have $h\cdot\Gamma_N=1$ by \eqref{sections}. No descent of the
auxiliary line to $S$ is assumed.

\par\Needspace{9\baselineskip}
\begin{proposition}\label{average}
For every multiple $M>N$ of $N$ one has $\Gamma_M=\Gamma_N$ and
\begin{equation}\label{grid}
 \Gamma_N=\frac{\displaystyle
 \sum_{t\in E[M]\setminus E[N]}(q_M)_*p_M^*[D_t]}
 {d_R\ell_M(M^2-N^2)} .
\end{equation}
Each term has $h$-degree $d_R\ell_M$ and is supported on arithmetic
Teichm\"uller curves.
\end{proposition}
\begin{proof}

At a cusp $c$ number the components $F_{c,k}$ cyclically, starting at
the component met by $D_0$. In $\Pic(Z_N)_{\Q}$ one has
\begin{equation}\label{vertical}
 B_N=D_0+h_N-\sum_c\sum_{k=1}^{N-1}\frac{k(N-k)}{2N}F_{c,k}.
\end{equation}
Indeed $B_N-D_0$ is rationally trivial on the generic fiber after
clearing torsion. Extend a rational function from that fiber to obtain a
vertical representative. Remove the coefficients at component zero by
subtracting whole fibers. The resulting base term is determined in the
Picard group by restriction to $D_0$, since $D_0|_{D_0}=-h_N|_{D_0}$
and $B_N|_{D_0}=0$. Each component meets $N$ sections. Its intersection
with $B_N$ is $1/N$, so the coefficients $b_k$ left at one cusp satisfy
$b_{k-1}-2b_k+b_{k+1}=1/N$ for $1\le k<N$, with $b_0=b_N=0$.
This gives \eqref{vertical}. Compare the component correction
for individual sections in \cite[Theorem~2.4]{Mir} and
\cite[Section~11.8]{SS}. Here restriction to the zero section
also fixes the degree-zero part of the base class. In the notation
of Burgos Gil--Kramer--K\"uhn \cite[(4.8)]{BKK},
the Jacobi divisor is $8B_N+4h_N$, since $12h_N=N\sum_c [F_c]$
for the whole fibers.

Write $M=uN$ and $d=\deg(X(M)/X(N))$. The natural morphism
$r:Z_M\to Z_N$ resolves the base change $xy=\eta^u$ at each old node
as in Sch\"utt--Shioda \cite[Section~5.2]{SS}.
Number the components compatibly. Over each old cusp the ramification index is $u$.
The coefficients of a pulled-back
vertical divisor at $uk$ are $u$ times the old coefficients.
On each inserted chain they interpolate linearly, since the pullback
has degree zero there. The zero section pulls back to the zero section.
By \eqref{vertical}, $B_M-r^*B_N$ is exceptional for $r$, with coefficient
$-j(u-j)/(2M)$ at $uk+j$ for $0<j<u$.

Compatibility of the root fields gives $g:G_M\to G_N$ by normalization,
with $p_Ng=rp_M$. The odd root field stays a field by the parametrization
in $w$, so $\deg g=d$ in both cases. On a dense open the source maps
agree, hence $q_M=q_Ng$ by separatedness. As $p_N$ is finite, $g$
contracts every component of the pullback of the exceptional difference.
Projection and $\ell_M=d\ell_N$ now give $\Gamma_M=\Gamma_N$.
Finally every old section avoids the nodes and pulls back with multiplicity
one. Pulling back
\[
 \sum_{t\in E[M]\setminus E[N]}D_t=M^2 B_M-N^2 r^*B_N
\]
by $p_M$ and pushing forward by $q_M$ proves \eqref{grid}.

Each new section avoids all collisions over the smooth base.
Its root lifts are horizontal and split after further level change.
Composition with multiplication by $M$ on the elliptic curve puts all
branch values over zero. Varying the lattice with the rational Betti
coordinates fixed thus gives a square-tiled Teichm\"uller disk modulo a
finite-index subgroup. The degree assertion follows from flatness and
$q_M^*h=p_M^*h_M$.
\end{proof}

The average in Proposition~\ref{average} retains degrees of maps to the
image and all components of the root pullback. Counting distinct images
once could change the weights. In the odd case all four roots are
included above each section. Write $\Gamma$ for the common class.

\section{One torsion orbit}

We compute the error cycle in \eqref{eq:rate} before estimating it.
Take a torsion parameter $t\notin\mathcal T$, set $m=\ord(Nt)$ and
take a root in the chosen component above $z=t$. As before, $C_t$ denotes the reduced
image closure of the orbit.

For a linear root put $x=mt\in E[N]$. For fixed $m$ we abbreviate
the size $H_N(m)$ of the congruence orbit to $H_N$. Let $B_2$ be the periodic
second Bernoulli polynomial. Thus
\[
 H_{N}=m^2\prod_{\substack{p\mid m\\p\nmid N}}(1-p^{-2}),
 \qquad B_2(y)=\{y\}^2-\{y\}+1/6 .
\]
Number the components by an oriented Tate coordinate at each cusp
$c$ and let $\htc$ denote height in $\R/\Z$, using the same orientation.
For $d$ prime to $N$ set $\alpha_{c,d}=\htc(d^{-1}x)$, where the inverse acts on $E[N]$.
Changing orientation negates the height and replaces $k$ by $N-k$.
The evenness of $B_2$ then leaves the geometric coefficient unchanged.
Write $\mu_{\rm ar}$ for the M\"obius function.

\begin{theorem}\label{orbit}
For a linear root we have in $\CH_1(S)_{\Q}$
\begin{equation}\label{eq:exact}
 \frac{[C_t]}{h\cdot C_t}-\Gamma_N
      =\frac1{\ell_N}(q_N)_*
       \left(\sum_c\sum_{k=1}^{N-1}e_{c,k}F_{c,k}
                       -\mathbf{1}_{t=0}h_N\right),
\end{equation}
where the coefficients are
\begin{equation}\label{coefficient}
 e_{c,k}=\frac N{2H_{N}}
 \sum_{\substack{d\mid m\\(d,N)=1}}\mu_{\rm ar}(d)
  \left(B_2(\alpha_{c,d})-B_2\left(\alpha_{c,d}-\frac{mk}{dN}\right)\right).
\end{equation}
For odd $s$ use the same formulas on the linear model of
\eqref{odd} at level $2N$, with $t$ replaced by the half $w$
specifying the chosen root. In particular the base term inside
the pushforward is then $-\mathbf{1}_{w=0}h_{2N}$. In both cases
\eqref{eq:rate} holds.
Set $N'=N$ for even $s$ and $N'=2N$ for odd $s$.
If $N\mid m$, or if a prime factor of $m$ is congruent to $1$ or $-1$
modulo $N'$, then
\begin{equation}\label{single}
 \frac{[C_t]}{h\cdot C_t}=\Gamma_N\qquad\text{in }\CH_1(S)_{\Q}.
\end{equation}
When $m$ is even, the prime condition may be taken modulo $N$ also for odd $s$.
\end{theorem}

\begin{proof}
First take a linear root, so $G_N=Z_N$. We compute on the surface
before taking the image. For the distribution of
components met by sections of odd prime order across singular
fibers see \cite[Theorem~6.3]{Mir} and \cite[Theorem~1.1]{MirSt}.
Here we fix each cusp and average over one congruence orbit.
The component of a torsion multisection is specified by a
congruence and a primitivity condition.

\smallskip\noindent\emph{Orbit and degree.}
The principal congruence subgroup at level $N$
has orbit
\[
 \mathcal V=\{v:mv=x,\ \ord(Nv)=m\},\qquad
 |\mathcal V|=H_{N}.
\]
Indeed, writing $v$ as a column modulo $Nm$ fixes its reduction
modulo $N$ and requires a nonzero column modulo every prime dividing
$m$. At $p\mid m$ with $p\nmid N$ the local special linear group is
transitive on primitive columns. At $p\mid\gcd(m,N)$ the specified
reduction is already primitive. In the ring modulo $p^{\ord_p(Nm)}$,
complete one column $V$ to a determinant-one basis $(V,W)$.
For the other column $V'$ use $W'=W/\det(V',W)$. The two bases
agree modulo $p^{\ord_p(N)}$. Their transition sends $V$ to $V'$.
Combine the local matrices by the Chinese remainder theorem and lift
to $\SL_2(\Z)$ by elementary matrices over the local rings. This
proves transitivity. Counting primitive lifts gives $H_{N}$ and
$H_{N}\ge m^2/\zeta(2)$.

Let $P$ be the closure of the reduced multisection of this orbit. It is irreducible.
The degree of $P\to C_t$ cancels on dividing by the $h$-degree, so
\[
 \frac{[C_t]}{h\cdot C_t}=\frac{(q_N)_*[P]}{H_{N}\ell_N}.
\]
For a function $\phi$ on the torsion points, exclusion of the
nonprimitive columns gives
\begin{equation}\label{mobius}
 \sum_{v\in\mathcal V}\phi(v)
 =\sum_{\substack{d\mid m\\(d,N)=1}}\mu_{\rm ar}(d)
   \sum_{(m/d)v=d^{-1}x}\phi(v).
\end{equation}
Here $d^{-1}$ acts on $E[N]$. In fact a column divisible by $d$
among the solutions of $mv=x$ satisfies $(m/d)v\in E[N]$, and the
converse holds as well.

\smallskip\noindent\emph{The cusp coefficients.}
The class $P/H_{N}-B_N$ is zero in the rational Picard group of the generic
fiber. To see this, split the orbit at level $Nm$ and take the norm
of the resulting torsion relation. For $t\ne0$ the multisection $P$
misses $D_0$, since the pullback of $D_0$ is exactly the zero
section upstairs and the orbit sections are disjoint from it.
For $t=0$ we have $H_{N}=1$ and $P=D_0$. Restricting to $D_0$ as
in \eqref{vertical} thus gives
\begin{equation}\label{difference}
 P/H_{N}-B_N=\sum_c\sum_{k=1}^{N-1} e_{c,k}F_{c,k}
                       -\mathbf{1}_{t=0}h_N
       \quad\text{in }\Pic(Z_N)_{\Q}.
\end{equation}
The last term comes from the normal line of $D_0$. This argument
determines the entire base class, including its degree-zero part.
Pushing forward gives \eqref{eq:exact} once we identify the coefficients.

Choose a lift of a cusp $c$ to level $Nm$ and let $y=\htc(v)\in[0,1)$
be the height of $v$ in the corresponding Tate chart. It is a primitive
row applied to Betti coordinates, modulo one. For $1\le k<N$ put
\[
  T_k(y)=(1-|Ny-k|)_+,\qquad J_k(y)=ky-\min(k,Ny).
\]
Then $P\cdot F_{c,k}/H_{N}$ is the mean of $T_k(y)$ over the orbit.
Indeed the pullback of $F_{c,k}$ at the lifted cusp has coefficient
$m$ at $mk$, decreasing linearly to zero at the neighboring old
components. A section at index $mNy$ therefore contributes $mT_k(y)$.
There are $\deg(X(Nm)/X(N))/m$ lifts. The sections push to the
orbit cycle with the full base degree when summed, by the generic
fiber calculation. Changing the lift permutes the orbit, with
the numbering of the old components held fixed.

Set $J_0=J_N=0$ in this calculation. As functions of the index $k$,
$J_{k-1}-2J_k+J_{k+1}=T_k$. Since $\int_0^1 T_k(y)\dint y=1/N$,
the unique solution to the intersection equations in \eqref{difference}
is
\[
 e_{c,k}=\frac1{H_{N}}\sum_{v\in\mathcal V}J_k(\htc(v))-\int_0^1 J_k(y)\dint y .
\]
Expansion on the intervals separated by $k/N$ gives
\[
 J_k(y)-\int_0^1J_k(u)\dint u
  =\frac N2\big(B_2(y)-B_2(y-k/N)\big).
\]
In the grid $lv=d^{-1}x$ the heights are $(\alpha_{c,d}+j)/l$, each
with multiplicity $l$, for $0\le j<l$. Apply \eqref{mobius} with
$l=m/d$. The multiplicity cancels the factor $1/l$ in
$\sum_{j=0}^{l-1}B_2((a+j)/l)=B_2(a)/l$, giving \eqref{coefficient}.
As a check take $m=1$ on the parameter surface. For $t=0$ one gets
$e_{c,k}=k(N-k)/(2N)$, recovering \eqref{vertical}. Summing over
all $N^2$ old sections gives zero for each component coefficient
by periodicity. The surviving term $-h_N$ agrees with
$\sum_t D_t-N^2B_N$. This check includes the collision sections
only as divisors on $Z_N$.

The oscillation of $B_2$ is $1/4$. Thus $|e_{c,k}|\le
N\,2^{\omega(m)}/(8H_{N})$. There are finitely many components at fixed
level, and the base term occurs only at $m=1$. Pairing their pushforwards with $A$ proves the estimate.

If $N\mid m$, every $m/d$ in \eqref{coefficient} is divisible by
$N$, so the two terms agree. For a prime $p\mid m$ congruent to
$\pm1$ modulo $N$, pair squarefree indices $d,pd$ with $d\mid m$ and $(d,pN)=1$.
The two arguments in the bracket are preserved modulo one or both
negated, while the M\"obius sign reverses. This proves \eqref{single}
in both cases for a linear root.

\smallskip\noindent\emph{Odd sum of slopes.}
Use \eqref{odd}. The family in $w$ has a linear root at level
$2N$. Let $D=\deg(X(2N)/X(N))$. The map $f:Z_{2N,w}\to Z_{N,z}$
has degree $4D$. To see that it is finite also at the boundary, take
Tate base parameters $\epsilon=\eta^2$ and fiber coordinates related
by $Z=W^2$. Component $j$ goes to $j\bmod N$ by squaring in the
multiplicative coordinate. For $j\ge N$ we divide $W^2$ by
$q=\eta^{2N}$ and use index $j-N$. At a node the coordinates
$W/\eta^j,\eta^{j+1}/W$ map to their squares, up to units.
There are no contracted curves. Every old section pulls back to its
four halves with multiplicity one. Hence $f^*B_N=4B_{2N}$.
The map factors through $g:Z_{2N,w}\to G_N$ by normalization,
with $\deg g=D$. The linear family's source map is $q_Ng$, and
projection gives $(q_Ng)_*B_{2N}/\ell_{2N}=\Gamma_N$.

For any chosen lift, $\ord(2Nw)=m$. Thus \eqref{coefficient} and
\eqref{eq:exact} apply with $N,t,q_N$ replaced by $2N,w,q_Ng$.
When $t=0$ only the zero half among the four choices contributes
the normal line term. The calculation at level $2N$ proves the error estimate and the prime condition. The
reduced image of a chosen lifted orbit is the same curve, since
the finite map of multisections is dominant onto its image.

It remains to prove the assertions at the original level for
even $m$ (in particular if $N\mid m$). Then $\ord(Nw)=2m$, since
$\ord(2Nw)=m$ is even. At level $N$ the orbit of $w$ has four
times the size of the orbit of $2w$, since $H_N(2m)=4H_N(m)$.
Indeed $2mw=mt=x$ with $x\in E[N]$, and doubling maps the orbit of
$w$ onto that of $t$. Each fiber has at most four points, hence
exactly four. Thus all four halves lie in one orbit
over the multisection $P$ of $z$. Its flat pullback $p_N^*P$ has
one component of multiplicity one, since the map is generically
\'etale there and finite. If $N\mid m$ or some $p\mid m$ satisfies
$p\equiv\pm1\bmod N$, the computation \eqref{difference} with
\eqref{coefficient} on the parameter surface gives $P/H_{N}=B_N$
independently of the root.
Pull back and divide the pushforward by $4H_{N}\ell_N$ to obtain
\eqref{single}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ell}]
Use Proposition~\ref{average} and Theorem~\ref{orbit} with
$\Gamma=\Gamma_N$. When $s$ is odd work on the linear model at
level $2N$ described above, and otherwise at level $N$. Denote this
level by $n_0$ and the map to $S$ by $Q$. The parameter on this
model is respectively $w$ or $z$. In both cases a multisection of
the chosen orbit has degree $H_{n_0}\asymp m^2$ over the modular curve.
By Lemma~\ref{family}, $Q$ is generically finite. Over some dense
open in $S$ it is finite flat. Only finitely many irreducible
multisections lie entirely in the complementary closed subset of the
parameter surface, so for large $m$ the degree onto the image is
bounded. In particular $h\cdot C_t\asymp m^2$.

Every proper affine invariant submanifold of the cone in this
family has complex dimension at most two, hence, if nonempty, is
a closed orbit after fixing area. Thus any sequence of distinct
curves equidistributes by \cite[Corollary~2.5]{EMM}. We record
a direct argument as well. The following error bound concerns
Lipschitz tests on the parameter torus. In \eqref{mobius}, the mean of a
Lipschitz function over a translated $l$ by $l$ grid differs from
the Haar integral by $O(l^{-1})$, uniformly in the translation.
After division by $H_{n_0}$ the error is
\[
 O\left(H_{n_0}^{-1}\sum_{d\mid m}m/d\right)
          =O\left((1+\log m)/m\right).
\]
On the suspension this applies in each compact base chart. The
projection of every orbit probability is the same lattice probability,
so compact charts suffice by tightness on the full torus bundle.
The omitted collision sections have zero Haar measure. Cutting off
in neighborhoods of these sections therefore gives convergence on
their complement as well. Bounded $m$ gives only finitely
many points, and Lemma~\ref{family} accounts for all the curves.

Theorem~\ref{th:current} now gives the current limit. Choose $t$ of
order $Nm$ with $m=N^j$ and $j\to\infty$. The degrees just computed
tend to infinity, and each normalized cycle equals $\Gamma$ by
\eqref{single}. Testing along this sequence against smooth closed
two-forms proves the homology assertion. Here rational cycle classes
are pushed to the coarse space and then taken in real homology.
Orbifold de Rham cohomology in the ordinary sense computes the real
cohomology of the coarse space by the local Poincar\'e lemma and
averaging over the finite chart groups.
\end{proof}

\section{The boundary and the choice of zero}\label{sec:example}

In \eqref{eq:gamma} all $N^2$ torsion sections enter with the same
weight. For a cotangent line only the sections at which the chosen
label takes part in a collision enter the formula. We
first determine how much of this difference the cotangent lines
detect. The remaining calculation takes place on the singular fibers.

\subsection{The collision parameters}

For $\varnothing\ne U\subseteq E[N]$ put $D_U=\sum_{t\in U}D_t$ and
\[
 B(U)=\frac{h_N+D_U}{|U|},\qquad
 \gamma(U)=\frac{(q_N)_*(p_N^*B(U)\cap[G_N])}{d_R\ell_N}.
\]
Thus $\Gamma=\gamma(E[N])$. Let $n_i=|\mathcal T_i|$ and
$n_* =|\mathcal T|$. Every label has a partner of different slope,
so $n_i>0$. By \eqref{sections}, \eqref{source} and projection,
\begin{equation}\label{eta}
 \eta_i:=\frac{\psi_i\cap[S]}{(\psi_i h)_S}=\gamma(\mathcal T_i),
 \qquad
 \eta_i(\psi_j)=\frac12+
       \frac{|\mathcal T_j\setminus\mathcal T_i|}{2n_i}.
\end{equation}
Here we write $\eta_i(A)$ for intersection with $A$.
Indeed, writing $\Theta_i=h_N+D_{\mathcal T_i}$ gives
$\Theta_i h_N=n_i\ell_N$ and
$\Theta_i \Theta_j=(n_i+n_j-|\mathcal T_i\cap\mathcal T_j|)\ell_N$.
The generic degree of $q_N$ cancels in the ratio.

We use one further divisor on $B$. For each vertical boundary
divisor $D$ let $\ell_D$ be the least common multiple of the prong
numbers at the passage between its two levels. In the stack convention
put $\Delta_{\rm v}=\sum_D\ell_D D$. We claim that
\begin{equation}\label{scale}
                q_N^*\Delta_{\rm v}=p_N^*D_{\mathcal T}.
\end{equation}
Since $p_N$ is finite, it suffices to check generic points over
collision sections and cusp components. At a generic point of a
cusp component the source has no lower level. At a collision let
$m_0$ be the order of the displacement $v$ after a common base change
as in Proposition~\ref{extension}. There is one lower level, even
if several groups collide. A node of local degree $e'$ above a tail
attachment has thickness $m_0/e'$ by admissibility. Its prong
number is $\kappa=e'$. In a uniformizing chart with reduced level
parameter $\sigma$, the smoothing parameter is a unit times
$\sigma^{\ell_D/\kappa}$ \cite[(6.7), (11.4) and Proposition~13.11]{BCGGM}.
Thus $\ell_D\ord\sigma=m_0$. All the nodes give the same equation,
and the level is counted once. Dividing by the base change index proves
\eqref{scale}.

\begin{proposition}\label{test}
A single $\eta_i$ agrees with $\Gamma$ on all $\psi_j$ precisely
when $\mathcal T_i=\mathcal T$. In a convex combination with the
same property every term of positive weight satisfies this condition.

A real linear combination $\sum_i w_i\eta_i$ agrees with $\Gamma$ on
$h,\Delta_{\rm v},\psi_1,\ldots,\psi_b$ if and only if its coefficients
are of the form $w_i=n_i u_i/n_*$ with
\[
 \sum_i u_i=1,\qquad
 \sum_i u_i\mathbf{1}_{\mathcal T_i}=\mathbf{1}_{\mathcal T}.
\]
Every such combination equals $\gamma(\mathcal T)$ in
$\CH_1(S)_{\R}$.
\end{proposition}
\begin{proof}
The first assertions follow from \eqref{eta} and
$\Gamma(\psi_j)=1/2$, since $\bigcup_j\mathcal T_j=\mathcal T$.
For the last assertion put $c=\sum_i w_i/n_i$ and
$v=\sum_i(w_i/n_i)\mathbf{1}_{\mathcal T_i}\in\R^{\mathcal T}$.
The divisor representing the combination on $Z_N$, with the common
normalization of $\gamma$, is $c h_N+\sum_t v_t D_t$.
By \eqref{sections} and \eqref{scale}, agreement on $h$ and
$\Delta_{\rm v}$ gives
$\sum_t v_t=1$ and $n_*c=\sum_t v_t$. Agreement on the cotangent
lines says that $v-c\mathbf{1}$ is orthogonal to every indicator
$\mathbf{1}_{\mathcal T_j}$. In particular it is orthogonal to $v$.
Since $\sum_t v_t=n_*c$, it is also orthogonal to $\mathbf{1}$.
Thus $\|v-c\mathbf{1}\|^2=0$.
Consequently the divisor is $B(\mathcal T)$, and $u_i=n_*w_i/n_i$
satisfies the two equations. Conversely those equations give this
same divisor, which has the required intersections.
\end{proof}

If $\mathcal T_r=\mathcal T$, \eqref{scale} and
\eqref{source} give $q_N^*(\Delta_{\rm v}-2\psi_r+h)=0$.
For these combinations and $\Gamma$, agreement on $h$ and the
cotangent lines then already implies agreement on $\Delta_{\rm v}$.

Taken together, the Hodge and nodal tests also detect a missing collision. For
$t\in\mathcal T$ put
$b_t=\sum_{I\in\mathcal P_t}(3|I|/2-2)>0$. Then
\begin{equation}\label{rh}
 q_N^*(12\lambda-\dst)=p_N^*\left(
     \tfrac{3b}{2}h_N+\sum_{t\in\mathcal T}b_tD_t\right).
\end{equation}
Indeed $12\lambda-\dst$ is the pushforward of the square of the
relative dualizing class \cite{Mum}. On the admissible cover this
dualizing class is the pullback from the target plus the ramification
sections. At the nodes logarithmic pullback has no zero.
Each section contributes twice the target cotangent class from
the cross term and minus half that class from its self-intersection.
The target square contributes twice $12h_N$ minus twice the target
nodal class, all pulled back by $p_N$. Substitution of the target
formulas in Proposition~\ref{extension} gives \eqref{rh}.
As $B_ND_t=0$, it follows that
\[
 12\eta_i(\lambda)-\eta_i(\dst)-\big(12L(\M)-K(\M)\big)
 =\frac{1}{n_i}\sum_{t\in\mathcal T\setminus\mathcal T_i} b_t .
\]
In particular, if a label misses a collision parameter the two predictions
cannot both be correct.

\subsection{A criterion on the normalization}

Let $\nu:S^\nu\to S$ be the normalization. The source map factors
through $q_N^\nu:G_N\to S^\nu$. Denote by $\gamma^\nu(U)$ and
$\Gamma^\nu$ the classes obtained by using this map in the definitions
of $\gamma(U)$ and $\Gamma$. These are specified lifts. Their
pushforwards are the original classes on $S$, and the proof of
Proposition~\ref{average} gives level independence of $\Gamma^\nu$
by uniqueness of factorization through the normalization.

This lift has a limit interpretation. Only finitely many curves
can lie in the closed set where $\nu$ is not an isomorphism.
The $h$-degrees tend to infinity with $m$, so for all sufficiently
large $m$ the orbit curve has a unique strict transform. In the
proof of Theorem~\ref{orbit} replace the source map by $q_N^\nu$
and, for odd $s$, compose with the same map from level $2N$.
The calculation on the parameter surface is unchanged. Thus
\eqref{eq:rate} holds on $S^\nu$ for every rational Cartier class
there, with the strict transform and $\Gamma^\nu$. More directly,
in \eqref{eq:exact} the error belongs to the span of a fixed finite
list of pushed-forward curves and a fiber class. Its coefficients
tend to zero. Thus the strict transforms normalized by $h$-degree
converge in $H_2(S^\nu,\R)$ to the class of $\Gamma^\nu$. No
topology on the Chow group is required.

Write $\eta_i^\nu=\gamma^\nu(\mathcal T_i)$. Projection as in
\eqref{eta} identifies this with the class of $\nu^*\psi_i$
capped with $[S^\nu]$ and normalized to have $h$-degree one.

At a cusp $c$ let $k_c(t)$ be the index of the component met by $D_t$.
For a nonempty subset $U\subseteq E[N]$ mark the indices $k_c(t)$ for
$t\in U$. Denote the multiset of cyclic gap lengths by $\mathcal G_c(U)$.
At a marked index $k$ let $d_-(k),d_+(k)$ be the distances to its two
neighbors in component steps. A single marked index gives one gap of
length $N$ and both distances are $N$. Put
\begin{equation}\label{energy}
 \mathcal E_N(U)=\frac1{|U|}-
 \av_{c\in\mathfrak C}\sum_{d\in\mathcal G_c(U)}(d/N)^3 .
\end{equation}

\begin{proposition}\label{spacing}
For every nonempty $U\subseteq E[N]$ the number $\mathcal E_N(U)$
is nonnegative. It vanishes precisely when at each cusp and each
marked index
\begin{equation}\label{gaps}
 \frac{|\{t\in U:k_c(t)=k\}|}{|U|}
          =\frac{d_-(k)+d_+(k)}{2N}.
\end{equation}
If $U$ contains $\mathcal T$ and satisfies \eqref{gaps}, then
$\gamma^\nu(U)=\Gamma^\nu$ in $\CH_1(S^\nu)_{\Q}$.
\end{proposition}

\begin{proof}
On a gap of length $d$ starting at $k$ give $F_{c,k+j}$ coefficient
$j(d-j)/(2N)$ for $0<j<d$. Let $E_0$ be the resulting divisor over
all cusps, with zero coefficients on marked components. Put
$C=B_N+E_0$ and $W=B(U)-C$. The degree of $B_N$ on every component
is $1/N$. Adding the cyclic second difference of the coefficients
of $E_0$ gives degree zero for $C$ on unmarked components and the
right hand side of \eqref{gaps} on marked ones.

Both $B(U)$ and $C$ are orthogonal to $E_0$. By \eqref{sections},
$B(U)^2=B(U)C=\ell_N/|U|$. Summing $j(d-j)$ over a gap gives
$(d^3-d)/6$. Consequently
\[
 C^2=CB_N=\frac{\ell_N}{N^2}
       +\sum_{c,d}\frac{d^3-d}{12N^2}
       =\sum_{c,d}\frac{d^3}{12N^2},
 \qquad -W^2=\ell_N\mathcal E_N(U),
\]
where each gap occurs once and $N|\mathfrak C|=12\ell_N$.

Since the sections are torsion, $W$ is trivial on the generic fiber
in the rational Picard group. It has a vertical representative.
Each polygon contributes the negative sum of the squares of
successive coefficient differences to $W^2$. Thus $\mathcal E_N(U)=0$
is equivalent to matching the component
degrees, precisely \eqref{gaps}. In this case $W$ comes from the
base. On any $D_t$ with $t\in U$, both $B(U)$ and $C$ restrict to
the trivial rational class by adjunction and disjointness. Hence
$W=0$ in $\Pic(Z_N)_{\Q}$.

Suppose now that $U$ contains $\mathcal T$. Every curve over an
unmarked component is contracted by $q_N$. Indeed, at its generic
point the labels on any one target component have the same slope.
Otherwise solving the collision equation in the other Betti
coordinate would mark this index. Their multiplicative coordinates
have fixed ratios, so the pointed target is constant up to
rescaling its components. There are finitely many admissible covers,
the top line is determined and there is no lower level. The finite
map $\nu$ shows that $q_N^\nu$ contracts the same curves. This kills
$E_0$ after pullback and pushforward, as required.
\end{proof}

For a coset of a subgroup of $E[N]$ the projected indices have equal
masses and are equally spaced. For two distinct cosets of the same
subgroup the projections either coincide or interlace. In the latter
case, if the projected subgroup has order $a$, the gaps alternate
between $d$ and $N/a-d$, with mass $1/(2a)$ at each index. Thus
\eqref{gaps} holds in both cases. For instance, for $0,z,z+U,z-U$
with $U$ of order three, the collision parameters form $\langle
U\rangle$ and the first label meets every collision. Hence
$\eta_1=\Gamma$. The second label meets just the collision at
$z=0$, so $\eta_2(\psi_1)=3/2$ by \eqref{eta}, while
$\Gamma(\psi_1)=1/2$.

For the full collision set we can recover the scalar
\eqref{energy} by intersection on the normalization.

\begin{theorem}\label{normal}
For $U=\mathcal T$, condition \eqref{gaps} is equivalent to
$\gamma^\nu(\mathcal T)=\Gamma^\nu$ in $\CH_1(S^\nu)_{\Q}$.
It is also equivalent to equality in rational homology or to
equality against all rational Cartier divisors. In fact there
is an ample rational divisor $A$ on $S^\nu$ such that
\begin{equation}\label{detect}
       (\gamma^\nu(\mathcal T)-\Gamma^\nu)\cdot A
              =\mathcal E_N(\mathcal T).
\end{equation}
\end{theorem}
\begin{proof}
Keep $C$ and $E_0$ from the preceding proof with $U=\mathcal T$.
We construct a linear system on $Z_N$ and descend its
map to $S^\nu$. We must check constancy on a general fiber and
exclude a curve in any special fiber of the resulting graph.
Write
$f=q_N^\nu$ and $p=p_N$. The curves contracted by $f$ lie exactly
above the unmarked components. Indeed, a horizontal curve pairs
positively with $p^*h_N$. On a smooth fiber $\Theta_i$ has positive
degree, and each marked component meets some $D_t$ with
$t\in\mathcal T_i$. Thus \eqref{source} rules out any other contraction.

First consider two general points in one fiber of $f$. Integration
of the projective differential recovers the elliptic target and
the map up to isomorphism and translation. The absolute periods
give the full target lattice, since a loop about a branch value can
correct the sheet change of any loop without changing its period.
Identify the two tori by the linear part. Write $\phi$ for the
first level frame, $\phi M$ for the second, with
$M\in\SL_2(\Z/N)$, and express the $t_i$ in frame coordinates.
For some common translation $u$ the two parameters satisfy
\[
        a_i(z'-z)+\phi(M-I)t_i=u\qquad\text{for all }i .
\]
For any parameter $y$ the same equality holds with $z,z'$
replaced by $y,y+(z'-z)$. Thus translation by $z'-z$ identifies
the two collision sets, including their partitions into coincident
labels. Both sets are nonempty subsets of $E[N]$, so
$z'-z=\phi e$ for a level vector $e$.

Let $H$ consist of the changes $(\phi,z)\mapsto(\phi M,z+\phi e)$
for which $t\mapsto M^{-1}(t+e)$ preserves $\mathcal T$ in frame
coordinates. These form a finite group acting on $Z_N$. Applying
$(M,e)$ and then $(M',e')$ gives $(MM',e+Me')$. The action is
on isomorphism classes of triples $(E,\phi,z)$. In particular
$(E,-\phi,-z)$ represents the same triple, but changing just the
sign of the frame acts by inversion on the fiber. We impose no
quotient by $\{\pm I\}$ in the definition of $H$.

For example, take a level-four basis $e_1,e_2$ and the branch
values $0,z-e_1,z-e_2,z-e_1-e_2$. All four halves of $t_*$
are defined at this level. Inversion alone takes
$\mathcal T=\{e_1,e_2,e_1+e_2\}$ to a different set.

Changes of level frame extend over the cusps, as do translations by torsion
sections in the smooth group of the generalized elliptic curve
\cite[Definition~2.1.3 and Section~4.3]{Ces}.
On each polygon the action preserves cyclic distances. Represent
$h_N$ by $(N/12)\sum_c\sum_k F_{c,k}$ using the discriminant.
Both the sum of all old sections and the sum of all cusp fibers
are invariant. The group permutes marked components, and reversing
a gap interchanges $j$ with $d-j$. Thus the representative of
$C=B_N+E_0$ is invariant as a divisor. All we need about the
covering root is that $p$ takes a general $f$-fiber into a single
$H$-orbit. Some elements of $H$ may change the root. We do not
identify $S^\nu$ with a quotient by $H$.

Choose $m$ clearing denominators in the invariant representative
of $C$ so that $mC$ has degree at least
two on every marked component and on the smooth fibers. Its line
bundle is generated on each fiber and has vanishing first cohomology
there. On a polygon it is trivial along each unmarked chain. A value
at one end determines the other. For a gap of length one the two
end values simply agree under the gluing at the node. A nonzero
value anywhere on an unmarked chain can therefore be propagated
to both ends. Take zero on the other chains. On each marked
component one can prescribe the two end values and a value at one
interior point by interpolation on $\PP^1$. This also generates the
bundle at the nodes, including when the two ends are distinct
points of a single marked component. The dual bundle has no sections on the polygon, which
has trivial dualizing sheaf. This proves the vanishing. Cohomology and base change now give relative generation.
Choose a sufficiently large $k$ divisible by $12$ so that twisting
the direct image by the corresponding Hodge power gives global
generation on $X(N)$. The bundle $L=\Ocal(mC+k h_N)$ is globally generated.

The divisor defining $L$ is integral and invariant, so $L$ is
naturally linearized. Products of all $H$-translates of
a section of $L$ span a base point free invariant system in
$L^{\otimes |H|}$. Indeed one can choose a section nonzero at every
point of a given finite orbit, by avoiding finitely many hyperplanes.
The resulting morphism $u_C$ is constant on $H$-orbits and
$u_C^*\Ocal(1)=L^{\otimes |H|}$. It contracts
precisely the unmarked components. For horizontal curves positivity
follows from the twist, since $B_N$ is nef by \eqref{sections}
and $E_0$ is effective and vertical.

Let $Y$ be the reduced image of $(f,u_C p)$ in the product of
$S^\nu$ with the projective space of this system. The projection
$Y\to S^\nu$ is proper, with fiber over $y$ supported on the
image of $f^{-1}(y)$ under $u_C p$. Each fiber of $f$ has only
finitely many irreducible components, of dimension at most one.
All its curve components are contracted by $u_C p$. Thus the
projection is finite. A general geometric fiber has just one point
by the orbit calculation. The function field extension is separable,
hence has degree one. Since $S^\nu$ is normal the projection is an
isomorphism. This last step is where normalization is needed.

Write $u_C p=\iota f$. Since $p$ is finite, $u_C p$ and $f$ contract
exactly the same curves. If $\iota$ contracted a
curve, a curve dominating it in $G_N$ would be contracted by
$u_C p$ but not by $f$. Thus $\iota$ is finite. The ample class
$A=\iota^*c_1(\Ocal(1))/(m|H|)$ satisfies
$f^*A=p^*(C+(k/m)h_N)$. In the projection formula
$p_*[G_N]=d_R[Z_N]$ cancels the factor $d_R$ in the cycle
definitions. Since $B(\mathcal T)$ and $B_N$ have equal fiber
degree and $CE_0=0$, this gives
\[
  (\gamma^\nu(\mathcal T)-\Gamma^\nu)\cdot A
   =\frac{(B(\mathcal T)-B_N)(C+(k/m)h_N)}{\ell_N}
   =\frac{B(\mathcal T)C-C^2}{\ell_N}.
\]
This is \eqref{detect}. Chow equality implies homological equality
and hence numerical equality. The numerical test and
Proposition~\ref{spacing} give the converse.
\end{proof}

In particular $\eta_i^\nu=\Gamma^\nu$ precisely when
$\mathcal T_i=\mathcal T$ and \eqref{gaps} holds for $\mathcal T$.
Indeed the first condition is forced by pushing down and applying
\eqref{eta}. More generally, a real combination of the $\eta_i^\nu$
equals $\Gamma^\nu$ in $\CH_1(S^\nu)_{\R}$ precisely when its
coefficients satisfy Proposition~\ref{test} and the same spacing
condition holds. To see this, push down and test on the indicated
divisors. The proof of Proposition~\ref{test} then gives $B(\mathcal T)$
on $Z_N$ before either pushforward, and \eqref{detect} applies.

\subsection{A height calculation}

We give the monodromy calculation of \cite[Lemma~6.4]{RP}
for a single smooth cover with a specified square root. In an oriented lattice
basis adapted to a cusp $c$, write $y$ for the height of $z$ modulo
one. Heights are the coefficients of the second basis vector.
Let $u_i$ and $u_R$ be real lifts of the branch and root heights,
and put $J_{\rm mon}=\sum_i u_i-2u_R\in\Z$. For a horizontal circle at
height $v$ avoiding the branch marks, the sheet change modulo two is
\begin{equation}\label{winding}
                    J_{\rm mon}+\sum_i\lfloor v-u_i\rfloor .
\end{equation}
Indeed choose an elliptic function $F$ with divisor
$\sum_i[P_i]-2[R]-(b-2)[0]$, with $P_i=a_i z+t_i$.
Such a function exists by \eqref{roots}. Its square root gives the
specified cover. In the lattice $(1,\tau)$ integrate
$w\,\dd\log F/(2\pi\ii)$ around a parallelogram with bottom height
$v$ and sides disjoint from the divisor. If $H,V$ are the winding
numbers along bottom and left sides in the positive directions, the
result is $V-\tau H$. By residues the height of the divisor in
the parallelogram equals
\[
 J_{\rm mon}+\sum_i\lceil v-u_i\rceil-2\lceil v-u_R\rceil
                   -(b-2)\lceil v\rceil .
\]
Reduction modulo two gives \eqref{winding} since $b$ is even.
Circles through auxiliary even orders may be displaced.

For the rest of this calculation suppose the sum of slopes is even
and fix a linear root. By Proposition~\ref{extension} we may work
on $Z_N$. Give the circle weight $1$ if the parity is even and $1/4$ if it
is odd. Denote the integral of this weight over $0<v<1$ by $f_c(y)$.
The lifts can be chosen affine in $y$ with constant $J_{\rm mon}$. The
function $f_c$ is continuous by dominated convergence and periodic
by the integral slope of the root. On each interval of the grid of
denominator $N$ it is affine. Indeed the order of the moving heights
can change only when their difference is integral. For unequal slopes
all such values of $y$ are projections of collision solutions, since
multiplication by a nonzero integer is surjective in the first
coordinate. Equal slopes give fixed differences. A common translation
may be used to keep one height at zero.

For a linear root the horizontal contribution, as in
\cite[Proposition~6.5]{RP}, is
\begin{equation}\label{eq:boundary}
 q_N^*\dhor=V_N,\qquad
 V_N=2N\sum_{c\in\mathfrak C}\sum_{k=0}^{N-1} f_c(k/N)F_{c,k}.
\end{equation}
To see this, take a transverse disk at a generic
point of $F_{c,k}$. In the Tate annulus the branch heights have limits
$u_i$ at $y=k/N$. A circle in the gap from $j/N$ to $(j+1)/N$
represents the node of the regular polygon between these components.
It has two unramified lifts of thickness one or one ramified lift of
thickness $1/2$. In the second case make a quadratic base change
and divide back by its degree. Contraction of an unmarked bridge
adds the adjacent thicknesses by multiplication of the smoothing
parameters. The sum over the $N$ gaps is therefore $2N f_c(k/N)$.
All surviving nodes have nonzero residues, and at a generic collision
there are only vertical nodes. This proves \eqref{eq:boundary}.

For the genus-three families with $K=14$ and $K=15$ below,
each collision is a single pair.
The two source nodes above its tail attachment have thickness one
and prong number one. Their common level passage has order one
by \eqref{scale}. Thus in these examples
\begin{equation}\label{paired}
 q_N^*\dred=V_N+D_{\mathcal T},\qquad
 q_N^*\dst=V_N+2D_{\mathcal T}.
\end{equation}
The divisors on the right are on the coarse parameter surface.
The multiplicities on the left are computed for the ambient stack
classes, by descent of powers as in Proposition~\ref{extension}.

By \eqref{sections},
\eqref{eq:gamma} and Theorems~\ref{th:current} and \ref{th:ell},
\begin{equation}\label{eq:samples}
 \frac{D_t V_N}{\ell_N}=24\,\av_c f_c(k_c(t)/N),\qquad
 K(\M)=24\,\av_c\int_0^1 f_c(y)\,\dd y .
\end{equation}
Indeed $B_ND_t=0$ for all old sections, each height occurs $N$
times at a cusp, and the trapezoidal rule integrates a periodic
piecewise affine function exactly on a grid containing its breakpoints.
For a higher-level section with no collisions the first formula at
that level gives the stable boundary ratio of its reduced image.
The cusps of $X(N)$ correspond to primitive rows modulo $N$ up to
sign, since completions to a basis differ by a shear. Both orientations
give the same integrals after reversing heights. We may average over
all primitive rows, and their reductions are uniform on primitive
rows at each divisor of $N$ by the Chinese remainder theorem.

\smallskip\noindent\emph{An independent count for the affine measure.}
We give a direct proof of the second identity of
\eqref{eq:samples} so that the numerical counterexample can be
checked independently of the current limit and the Chow class. The target lattice
$\Lambda$ has covolume $1/2$ on the area-one source. Fix an
unoriented primitive vector $\{\pm u\}$ of $\Lambda$. An open
gap of relative height $a$ between successive distinct branch heights
lifts to two cylinders of circumference $|u|$ and total area $a$
in the even case, or one of circumference $2|u|$ and area $a$
in the odd case. Each bounding circle contains a branch value, whose
entire preimage is ramified, so these cylinders are maximal.
All cylinders arise in this way since their core curves project to
closed geodesics.

Conditioned on the lattice, the level frame is uniform and $z$
has uniform flat area by Lemma~\ref{family}. The height row for
$u$ is therefore uniform among primitive rows up to sign, and $y$
is uniform modulo one. The mean number of unoriented primitive
vectors of length at most $T$ is
$\pi T^2/(2\,\mathrm{covol}(\Lambda)\zeta(2))$
by Siegel's mean value formula \cite{Siegel} and M\"obius inversion.
Using cutoffs $T$ and $T/2$ for the two parities gives respective
weights $1$ and $1/4$. Dividing the expected area count by $\pi T^2$
and multiplying by $4\pi^2$ gives exactly $24\,\av_c\int_0^1 f_c(y)\,\dd y$.

\smallskip\noindent\emph{A single curve.}
Take a level-eight basis $U,V$ and branch values $0,2U,z,z+2V$,
with $R=z+U+V$. On a primitive row $(i,j)$ modulo eight we can use
heights $0,2i/8,y,y+2j/8$, with $J_{\rm mon}=0$. In the double integral over
$v,y$ the variables $v,v-y$ modulo one are independent. The sign
$(-1)^{\text{sheet change}}$ therefore has mean
\[
                (1-4\|i/8\|)(1-4\|j/8\|),
\]
where $\|u\|$ is distance to the nearest integer. Indeed each pair
has mean sign $(-1)^{\lfloor 2u\rfloor}(1-2\{2u\})=1-4\|u\|$.
The product sums to zero over all rows and over the even rows
separately. Since the weight is $5/8$ plus $3/8$ times the sign,
\eqref{eq:samples} gives $K=15$.

\par\Needspace{15\baselineskip}
At level twenty-four take $t=(11,3)/24$ in compatible coordinates.
Then $\ord(8t)=3$. For a primitive row $(i,j)$ modulo 24 put
$M=(0,6i,11i+3j,11i+9j)$. The sum of these lifts is twice the
root lift. Let $n(i,j)$ count the integers $0\le l<24$ for which
$\sum_{a\in M}\lfloor(l-a)/24\rfloor$ is odd, retaining repetitions.
Summing for $0\le i,j<24$ with $\gcd(i,j,24)=1$ gives
\[
\begin{array}{c|rrrrrr}
 n(i,j)&4&6&8&12&18&20\\ \hline
 \text{number of rows}&24&88&48&96&104&24 .
\end{array}
\]
There are no collisions. Hence
\[
       \frac{\dst\cdot C_t}{h\cdot C_t}
       =24-\frac{18\cdot4512}{24\cdot384}=\frac{243}{16}\ne15.
\]
As a check, at level eight write $f_{c,k}=f_c(k/8)$ with cyclic
indices. Intersecting \eqref{eq:exact} with $\dst$ and using
\eqref{eq:boundary} gives the correction
\[
  24\,\av_c\sum_{k=1}^7 e_{c,k}
       (f_{c,k-1}-2f_{c,k}+f_{c,k+1})=\frac3{16}.
\]
Here $m=3$, $H_8=8$ and $x=(11,3)/8$.
The collision sections contribute zero since each meets both
the orbit multisection and $B_8$ with intersection number zero.

\subsection{Gluing at the boundary}

The divisor in Theorem~\ref{normal} need not descend to $S$. We
give a family in which the two curve classes agree in the Chow group of $S$.

\begin{proposition}\label{glue}
Let $U$ have odd order $d\ge5$, and let $a$ be an integer with
$\gcd(a(a-1),d)=1$. Take branch values
\[
                    0,\quad z,\quad z+U,\quad z+aU
\]
and the connected root cover. Then $\eta_1=\gamma(\mathcal T)=
\Gamma$ in $\CH_1(S)_{\Q}$, whereas
$\gamma^\nu(\mathcal T)$ and $\Gamma^\nu$ are numerically distinct.
\end{proposition}

\begin{proof}
Work at level $N=2d$. The collision parameters in order are
$u_0=0,u_1=-U,u_2=-aU$, and all involve the first label. At a cusp
$c$ put $k_j=k_c(u_j)$. All three indices are even. Since every
difference of distinct parameters generates $\langle U\rangle$, the
indices are either all zero or all distinct. At some cusp $-U$ has
height $1/d$, by completing its primitive vector modulo $d$ to a
basis and lifting the height row modulo $2d$ by the Chinese
remainder theorem. For three equal masses \eqref{gaps} would force the three gaps
to be equal. Here the gap from $0$ to $1/d$ in turns is shorter
than $1/3$, so \eqref{gaps} fails. This proves the assertion on $S^\nu$.

On $Z_N$ put $P(k)=k(N-k)/(2N)$ for $0\le k<N$ and extend it
periodically. A vertical representative of $B(\mathcal T)-B_N$ has
coefficients
\[
 v_c(k)=\frac13\sum_{j=0}^2\bigl(P(k-k_j)-P(-k_j)\bigr).
\]
Indeed the cyclic second difference of $P$ is the point mass at
zero minus $1/N$, giving the required component degrees. The
coefficients at zero vanish, and restriction to $D_0$ removes
the remaining base class. For every nonzero $t\in E[N]$,
intersecting \eqref{vertical} with $D_t$ gives
$\sum_c P(k_c(t))=\ell_N$, since $B_N D_t=0$. For each fixed $i$
exactly two of the $u_i-u_j$ are nonzero, as are two of the
$-u_j$. Hence
\begin{equation}\label{cancels}
                       \sum_c v_c(k_c(u_i))=0 .
\end{equation}

It remains to check that the cycles multiplying these coefficients
are the same at different cusps. Unmarked components are contracted,
and at a cusp with coincident indices the marked coefficient is
zero. Fix $i$ and a cusp with distinct indices. In Tate coordinates
write $q=\epsilon^N$ and $z=Z\epsilon^{k_i}$ at the generic point of
$F_{c,k_i}$. The stable target is a triangle. One component carries
labels $1$ and $i+2$, and each of the others carries one of the two
remaining labels. Order the last two components by their labels.
On the first component put the nodes in this order at
$0,\infty$ and label $1$ at $1$. Only this component has a
modulus. The coordinate of label $i+2$ is a
nonzero constant times $Z$ or $Z^{-1}$, according to the order of
the two nodes. It parametrizes the same pointed targets with degree
one at every such cusp.

\smallskip\noindent\emph{The two boundary maps.}
Take the linear model of the proof of Theorem~\ref{orbit} at
level $2N$, with $z=2w$, $R=3w+\rho$ and $2\rho=(1+a)U$. Denote
its maps to $Z_N$ and $G_N$ by $f$ and $g$, so $f=p_Ng$ and
$\deg g=D=\deg(X(2N)/X(N))$. For a cusp $c'$ over $c$ choose
compatible Tate coordinates. Over the component of index $k_i$
the two indices upstairs are $k_i$ and $k_i+N$. The corresponding
heights of $w$ differ by $1/2$. The branch values downstairs agree,
since the two halves differ by a half period. Keeping the same
real lifts of the branch heights, the lift of the root height increases by $3/2$.
Thus $J_{\rm mon}$ decreases by three and the sheet change
in \eqref{winding} switches on all three edges.
Starting at the doubly marked component, the possible patterns
are $(0,1,0)$ and $(1,0,1)$, with $1$ denoting ramification.
Indeed, on each component the number of ramified nodes has the parity
of its number of branch marks.

For a fixed pattern the double cover of each rational component is
determined by its nonempty even branch set. An unramified edge
has two ways of matching its two pairs of preimages. The unramified
edges form a forest, so starting at a root of each tree we can
correct these choices successively by deck transformations on
the children. All other edges have a single gluing. The source is
stable by log Riemann--Hurwitz. The form is the pullback of the
logarithmic differential of the triangle, unique up to scale,
and all nodes are horizontal.

It follows that for each pattern the coarse image depends only on
the ordered cross ratio. More explicitly, the coordinate $W$ on
either component upstairs maps by $Z=W^2$ up to a nonzero constant.
The two points $W,-W$ have the same pattern and give the same
coarse point by the preceding uniqueness. Thus the map factors
rationally through $\C(W^2)$ and extends from the cross ratio
line to $\PP^1$ by properness of $S$. Ordering the two singly
marked components by their labels identifies the two maps
$\Phi_{i,0},\Phi_{i,1}:\PP^1\to S$ across all these cusps.
A reversal of the cyclic ordering only changes the choice of
coordinate on the line.

\smallskip\noindent\emph{The cycle multiplicities.}
Write $F'_{c',j}$ for the polygon components at level $2N$.
Each cusp above $c$ has ramification index two, so there are $D/2$
such cusps. The equation $\epsilon=\eta^2$ gives
\[
   f^*F_{c,k_i}=2\sum_{c'\mid c}
          (F'_{c',k_i}+F'_{c',k_i+N}).
\]
Each component on the right maps to the cross ratio line with
degree two. Thus, writing $Z_{i,b}=(\Phi_{i,b})_*[\PP^1]$, we
obtain an identity of cycles
\[
 \begin{aligned}
 D(q_N)_*p_N^*F_{c,k_i}
   &=(q_Ng)_* f^*F_{c,k_i}\\
   &=2\cdot(D/2)\cdot 2\,(Z_{i,0}+Z_{i,1}).
 \end{aligned}
\]
For the first equality take the discrete valuation ring at the
generic point of each component of $p_N^*F_{c,k_i}$. The sum of
ramification indices times residue degrees above it is $D$, so
projection holds before passing to rational equivalence. The last
factor of two comes from $W\mapsto Z$, independently of the degree
of $\Phi_{i,b}$ onto its image. Thus the pushforward downstairs
is $2(Z_{i,0}+Z_{i,1})$ for every cusp with distinct indices.
Equation~\eqref{cancels} cancels these cycles for each $i$,
since the omitted cusps have coefficient zero. This proves the
Chow equality on $S$.

One can check the degrees against $2\psi_1$. At a cusp with
distinct indices $\Theta_1 F_{c,k_i}=1$. If $F'$ is either of
the two components above it at $c'$, then $f_*F'=2F_{c,k_i}$
and $(q_Ng)_*F'=2Z_{i,b}$ for the corresponding pattern $b$.
Thus \eqref{source} gives $(2\psi_1)Z_{i,b}=1$. The two patterns
with multiplicity two give total degree four, as required by
$\deg p_N=4$.
\end{proof}

In particular these image surfaces are nonnormal. A level frame
distinguishes the cusps. The stable pointed target without that
frame, even with the admissible cover, need not distinguish them.
For $d=5$ and $a=2$ the phenomenon can be seen on the $36$ cusps
of level ten. The height of $U$ up to sign is $0,1/5,2/5$ at
$6,15,15$ cusps respectively, by counting primitive rows modulo ten
up to sign. The last two groups are drawn below, with the
height of $-U$ positive and measured clockwise from the top.
The filled vertices correspond to $u_0,u_1,u_2$. The central
number is the coefficient $v_c(k_1)$.
\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(112,39)%
\def\decagon{%
\linethickness{0.45pt}%
\polygon(0,12)(7.06,9.71)(11.41,3.71)(11.41,-3.71)(7.06,-9.71)%
(0,-12)(-7.06,-9.71)(-11.41,-3.71)(-11.41,3.71)(-7.06,9.71)%
\def\vertex##1##2{\put(##1,##2){\color{white}\circle*{1.6}\color{black}\circle{1.6}}}%
\vertex{7.06}{9.71}\vertex{11.41}{3.71}\vertex{11.41}{-3.71}%
\vertex{7.06}{-9.71}\vertex{0}{-12}\vertex{-7.06}{-9.71}%
\vertex{-11.41}{-3.71}\vertex{-11.41}{3.71}\vertex{-7.06}{9.71}%
\put(0,12){\color{link}\circle*{2.4}}%
\put(0,15.3){\makebox(0,0){\small$u_0$}}}%
\put(29,21){\decagon%
\put(11.41,3.71){\color{link}\circle*{2.4}}%
\put(7.06,-9.71){\color{link}\circle*{2.4}}%
\put(15.8,3.71){\makebox(0,0){\small$u_1$}}%
\put(11.2,-10.8){\makebox(0,0){\small$u_2$}}%
\put(0,0){\makebox(0,0){$-2/15$}}%
\put(0,-17){\makebox(0,0){\small Gaps $2,2,6$}}}%
\put(83,21){\decagon%
\put(7.06,-9.71){\color{link}\circle*{2.4}}%
\put(-11.41,3.71){\color{link}\circle*{2.4}}%
\put(11.2,-10.8){\makebox(0,0){\small$u_1$}}%
\put(-15.8,3.71){\makebox(0,0){\small$u_2$}}%
\put(0,0){\makebox(0,0){$+2/15$}}%
\put(0,-17){\makebox(0,0){\small Gaps $4,4,2$}}}%
\end{picture}
\end{center}
The equal counts cancel the displayed coefficients. On the
normalization the gaps enter cubically. Including the six single
gaps gives
\[
 \mathcal E_{10}(\mathcal T)
 =\frac13-\frac{6\cdot10^3+15(2^3+2^3+6^3)+15(4^3+4^3+2^3)}
                   {36\cdot10^3}=\frac1{75}.
\]

\subsection{A three-torsion family}

\begin{proof}[Proof of Theorem~\ref{th:counter}]
The chosen root satisfies $2R=2z+U+V$. Work at level six with
the induced basis of $E[3]$. Write $a/3,b'/3$ for the heights
of $U,V$, with $a,b'\in\{0,1,2\}$ not both zero. We may take
$J_{\rm mon}=a+b'$ in \eqref{winding}, using the lift $u_R=y-(a+b')/3$.
At $y=k/3$ let $o_k$ be the number of thirds of the height
circle with odd sheet change. Explicitly
count $l=0,1,2$ for which
\[
 a+b'+\sum_{u\in(0,a,k,k+b')}
                      \left\lfloor\frac{l-u}{3}\right\rfloor
\]
is odd. The entries of the tuple are taken with multiplicity.
\[
\begin{array}{c|ccc}
 (a,b')&o_0&o_1&o_2\\ \hline
 (0,1),(0,2),(1,0),(2,0)&2&2&2\\
 (1,1),(2,2)&0&2&2\\
 (1,2)&2&0&2\\
 (2,1)&2&2&0
\end{array}
\]
Here $24f_c(k/3)=24-6o_k$. All breakpoints lie on this smaller
grid. The sum of the three columns with row multiplicities is
$40$, so by \eqref{eq:samples}
\[
                          K=24-6\frac{40}{8\cdot3}=14 .
\]
For the four collisions $t=0,U,-V,U-V$ take respectively
$k=0,a,-b',a-b'$ modulo three. Each selected column, summed over
the eight rows, gives $12$. Thus $D_t V_N=15\ell_N$ for each of
these four sections.

The relative tangent is generated modulo constant velocities by
$(0,0,1,1)$. Any zero is an admissible endpoint with reference zero
in the other pair. Integrating over any cross-pair path
evaluates to $\pm1$ on the indicated generator and gives a coordinate. For every label $i$, put
$\Theta_i=h_N+\sum_{t\in\mathcal T_i}D_t$. Exactly two of the four
collisions involve it. By \eqref{sections} and \eqref{source},
\[
 2q_N^*\psi_i=\Theta_i,\qquad \Theta_i h_N=2\ell_N,\qquad
 \Theta_i V_N=30\ell_N,\qquad \Theta_i D_{\mathcal T}=2\ell_N .
\]
The degree of $q_N$ cancels from \eqref{eq:prediction}. Substitution
in \eqref{eq:boundary} and \eqref{paired} gives $15,16,17$ in the
order stated.

\smallskip\noindent\emph{The Hodge quotient.}
We can compare the two Hodge pairings without choosing a reduced boundary.
Here $b_t=1$ at every collision. Apply \eqref{rh} to $\eta_i$ and
the formula of Eskin, Kontsevich and Zorich
\cite[Theorem~1]{EKZ} to the affine measure. Since
$12\kappa_{(1^4)}=6$, we get
\[
 12\eta_i(\lambda)=17+6+1=24,\qquad
 12L=14+6=20.
\]
The proper map to the incidence variety closure is an isomorphism
over the open stratum \cite[Theorems~1.2--1.3]{BCGGM}. It pushes
the fundamental cycle to the fundamental cycle. The classes
$h,\psi_i,\lambda,\dst$ come from that closure, so projection gives
the same Hodge and stable boundary quotients there. In particular
the Hodge quotient is $2$ for every admissible choice, whereas
$L=5/3$.

Already $\lambda-2h$ pairs to zero with every $\eta_i$ and to
$-1/3$ with $\Gamma$. This proves the assertion about real linear
combinations on the incidence variety compactification. An independent
cotangent test follows from \eqref{eta}, which gives in label order
\[
 \big(\eta_i(\psi_j)\big)_{i,j=1}^4=
 \frac14\begin{pmatrix}
 2&4&3&3\\
 4&2&3&3\\
 3&3&2&4\\
 3&3&4&2
 \end{pmatrix}.
\]
Each row sums to $3$. The intersection with $h$ is one for every
$\eta_i$ and for $\Gamma$, so the coefficients of any representation
would sum to one. But $\Gamma(\sum_j\psi_j)=2$. These tests all come
from the ambient incidence variety compactification.

For comparison with \cite[Theorem~4.3]{CMZ}, compose the double
cover with multiplication by three. On the open set $3z\ne0$ its
two branch values are $0,3z$. The cotangent line at $3z$ on the
stabilized two-pointed target pulls back on the level-six surface
to $h_6+\sum_{t\in E[3]}D_t$, by the same collision calculation
as in Proposition~\ref{extension}. This involves nine sections.
Each $2q_6^*\psi_i$ involves only two, and the auxiliary target
$(E,0,6z)$ of \eqref{source} uses all thirty-six. The normalized class
from the nine sections of the $3z$ construction is $\Gamma$. Indeed the proof of
Proposition~\ref{spacing} applies to $E[3]$ in place of
$\mathcal T$, since $E[3]$ contains all collisions and projects
uniformly onto a subgroup at every cusp.

\smallskip\noindent\emph{The intrinsic boundary.}
It remains to compute the ratio when each boundary component of
the normalized coarse surface is counted once. We normalize to
separate local branches, which need not be distinguished on a
linear locus \cite[Theorem~1.6]{BDG}.

The proof of Proposition~\ref{extension} works here already at
level three. Only the chosen root is needed. Its translation
$-U-V$ and all the collisions are defined at this level, all nonzero
slope differences have absolute value one, and the full level is fine. The disk base changes used for admissible covers
are still allowed. The map from $Z_3$ to the normalized coarse image
is birational. Integration recovers the torus with the first branch
value as origin, and the next three labelled values recover $U,z,V$.
The reduced inverse boundary consists of the four collision sections
and the whole polygon fibers. At a collision the marked target
acquires a tail. At a cusp its dual graph retains a cycle. In both
cases the nodes lift to nodes of the already stable marked source.
The reduced inverse boundary pushes to the reduced boundary
since the map is birational with normal target. For the same $\Theta_i$
at this level the sections contribute $2\ell_3$, and the fibers
contribute $2|\mathfrak C|=8\ell_3$ by \eqref{sections}. Division by
$2\ell_3$ gives $5$.

\smallskip\noindent\emph{Stabilizers on the boundary.}
We finish with the intrinsic boundary of the normalized substack
$\mathcal X$. Its coarse space is $S^\nu$. Indeed, in a finite
quotient chart normalize the reduced branches and retain the group
action. The quotient is normal, finite and birational over the old
coarse space. At a general interior point a projective automorphism
descends by integration to the elliptic target. It fixes $0,U$,
so it is the identity there. The generic stabilizer thus has order
two, generated by the deck involution.

Write $e_D$ for the stabilizer order at a general point of a boundary
branch $D$ of $\mathcal X$, and $r_D=e_D/2$. At such a point a normal
chart is smooth and the stabilizer fixes the divisor pointwise
locally. By finite group linearization its action in the transverse
coordinate has kernel the generic stabilizer. The coarse parameter is
therefore the $r_D$-th power of the transverse coordinate up to a unit.
In particular, if a target node has thickness $l$ in coarse units and
a source node over it has local degree $m$, then
\[
                              r_D l/m\in\Z .
\]
Indeed the birational map from $Z_3$ is an isomorphism at the
generic point of each surviving branch. On a common further disk of
index $n$ over the chart, admissibility gives source thickness
$nr_Dl/m$. The admissible marked source is stable, so by separatedness
this equals $n$ times the integral chart thickness at the corresponding
node. It is important here to compare individual nodes.

The stabilizer injects into the automorphism group of the underlying
labelled source preserving the projective level forms. At the cusps
all nodes are horizontal. At a collision the two vertical prong
numbers are one. In either case the kernel from level rotations is
trivial \cite[(6.14) and proof of Theorem~1.3]{BCGGM}. The four
collision sections survive since $h$ has positive degree on each.
On the genus-two top component the two remaining branch values
differ by a nonzero point of order three. As above, only the deck
group remains on top. Its action determines the images of the
attachments on the rational tail, which has two fixed labels.
Thus $r_D=1$ on the sections.

The four cusps at level three correspond to the height rows
$(a,b')$ up to sign. For component $k$ the branch heights in
thirds are $0,a,k,k+b'$. A component survives precisely when $k$
is among $0,a,-b',a-b'$ modulo three. These are the four section
indices with incident pairs $13,23,14,24$. Counting the indices
incident to a fixed label gives the total $\Theta_i$-degrees in
the table, the same for each label. The types list the numbers of
labels on the occupied target components.
\[
\begin{array}{c|ccc}
 (a,b')&k=0&k=1&k=2\\ \hline
 (1,0)&3+1&3+1&\text{contracted}\\
 (0,1)&3+1&\text{contracted}&3+1\\
 (1,1)&2+2&2+1+1&2+1+1\\
 (1,2)&2+1+1&2+2&2+1+1
\end{array}
\qquad
\begin{array}{c|cc}
 \text{type}&\deg\Theta_i&r_D\\ \hline
 3+1 &4&1\\
 2+2 &2&1\\
 2+1+1&2&2
\end{array}
\]

For type $3+1$, \eqref{winding} gives one ramified edge of
thickness two after the empty bridge is removed, and one unramified
edge of thickness one. The elliptic source component has three
fixed ramification marks. With one as origin, its deck involution
is inversion and commutes with every automorphism fixing the origin.
The induced automorphism on the rational quotient fixes three
points. Hence the action is at most the deck group, and it determines
the other rational component's action on the three attachments.

For type $2+2$ both target nodes are unramified. On each rational
source component put the two marks at $0,\infty$. The attachments
are $\{\pm u,\pm v\}$ under the quotient $x\mapsto x^2$. The ratio
$u^2/v^2$ varies, since the two target marks have different slopes.
A scaling interchanging the pairs would make this ratio its own
inverse. Generically only the two signs remain, and they must agree
across an unramified pair. Thus again $r_D=1$.

For the surviving components of type $2+1+1$ the two edges from the
doubly marked component are ramified of thickness one by
\eqref{winding}. Hence $r_D$ is even. The elliptic component has
two fixed marks and two fixed ramification nodes leading to
distinct labelled rational components. Its action has order at most
two as above. The two nodes between the rational components can
only be permuted simultaneously, determining both remaining actions.
Thus $e_D\le4$, forcing $r_D=2$.

Coarse pushforward weights the fundamental cycle by $1/2$ and the
reduced branch by $1/e_D$ \cite{Vistoli}. Since $\ell_3=1$, the
intrinsic quotient on $\mathcal X$ is
\[
       \frac{\psi_i\cdot\partial_{\rm red}\mathcal X}
            {(\psi_i h)_{\mathcal X}}
          =\frac{2+4+2+2/2}{2}=\frac92 .
\]
Before normalization this gives an upper bound. Indeed the finite
representable normalization pushes the reduced boundary to a cycle
dominating the reduced image boundary, and $\psi_i$ is nef by
\eqref{source}, \eqref{sections} and projection.
\end{proof}

\subsection{A genus-four separation on the incidence variety closure}

In genus four take a basis $U,V$ of $E[2]$, set $W=U+V$, and use
the six branch values and root
\[
  0,\quad z,\quad z+W,\quad 2z,\quad 2z+U,\quad 2z+V,
  \qquad R=4z+W .
\]
Here $2R=8z$. A collision with the first label occurs precisely for
$2z\in\{0,U,V\}$. The remaining pairs of unequal slopes differ
by one in slope, so their collisions occur in $E[2]$. It follows
that $\mathcal T_1=\mathcal T$ has twelve points. Thus $\eta_1$
agrees with $\Gamma$ on the divisors of Proposition~\ref{test}.

Take level four. For a primitive row $(i,j)$ modulo four let
$m_k$ count members of $\mathcal T$ at height $k/4$, and let $o_k$
count quarters with odd monodromy at this height. In units of
quarters the branch heights are
\[
  \mathbf u=(0,k,k+2(i+j),2k,2k+2i,2k+2j).
\]
The root lift $4k+2(i+j)$ gives $J_{\rm mon}=0$. Thus $o_k$ counts
$l=0,1,2,3$ for which $\sum_{a\in\mathbf u}\lfloor(l-a)/4\rfloor$ is odd.
For $m_k$ project the three cosets of $E[2]$ with representatives
$(0,0),(1,0),(0,1)$ in the same units. Each coset contributes twice
at its representative's height and twice at the opposite height.
These rules give the following table. The last two columns average
$24f_c(k/4)=24-18o_k/4$ over the four indices, first uniformly and
then with weights $m_k/12$.
\[
\begin{array}{c|c|cc|cc}
 (i,j)\bmod 2&\text{rows}& (m_k)& (o_k)&
 \text{uniform}&\text{collisions}\\ \hline
 (1,0),(0,1)&8&(4,2,4,2)&(0,2,0,2)&39/2&21\\
 (1,1)&4&(2,4,2,4)&(4,2,0,2)&15&15
\end{array}
\]
All four components are marked at every cusp. Already
\eqref{energy} gives $1/12-1/16=1/48$ on the parameter surface.
We now detect the difference on the image itself.

The uniform average computes $K$ by \eqref{eq:samples}.
The second computes $\eta_1(\dhor)$ since $h_NV_N=0$.
It also computes $\eta_1(\dst)$, as the remaining terms are
supported on collision sections and $\Theta_1 D_t=0$ on each of them.
Hence
\[
 K=18,\qquad \eta_1(\dst)=19,\qquad
 L=\frac{18+9}{12}=\frac94,\qquad
 \eta_1(\lambda)=\frac{19+9}{12}=\frac73,
\]
where the two Hodge pairings follow from \eqref{rh}.
In fact a single divisor from the incidence variety compactification
separates the entire span. In label order we have
\[
 (n_i)=(12,3,3,4,6,6).
\]
The collisions at $U,V$ are three disjoint pairs each, those at $0,W$
are single triples, and the other eight are single pairs. A pair
contributes $2$ to the nodal class and a triple contributes $1/2$,
by the local degrees at the tail attachment. Together with \eqref{rh}
this gives
\[
 q_4^*(12\lambda)=V_4+9h_4+3D_{\mathcal T}+6(D_U+D_V).
\]
By the table and \eqref{eq:samples}, $D_tV_4/\ell_4$ is $24$ for
$t=U,V$ and $18$ at the other ten collisions. Indeed on rows of
parity $(1,1)$ the two special points have height $2/4$, the
points $0,W$ have height zero, and the other eight have odd index.
Averaging over the two axial parities gives the stated values
after including the rows of parity $(1,1)$.
Every $\mathcal T_i$ contains $U,V$. Hence
\[
 12\eta_i(\lambda)=24+48/n_i,\qquad \eta_i(\psi_1)=6/n_i .
\]
Thus $12\lambda-8\psi_1-24h$ pairs to zero with every $\eta_i$
and to $-1$ with $\Gamma$. All three classes descend to the
incidence variety compactification, so the separation persists there.

\par\Needspace{16\baselineskip}
\subsection{Degree growth}
Take the families with $K=14$ and $K=15$ at the common level $24$. They lie in one connected component of the labelled stratum.
Indeed on a common smooth elliptic curve fix the first branch value
at zero and let $P_2,P_3,R$ vary, taking $P_4=2R-P_2-P_3$.
Distinctness cuts out a connected open subset of $E^3$ containing
points of both families. The pullbacks of a fixed nonzero form give
the required connection.

In each family choose $t$ of order $24m$ with $m=24^j$ for $j\ge1$.
By \eqref{single} the normalized nodal degrees of the resulting
curves are exactly $14$ in one family and $15$ in the other.
Their $h$-degrees tend to infinity by the proof of
Theorem~\ref{th:ell}. Alternating between the two sequences and
passing far enough ahead at each step gives strictly increasing
degrees but no limit even on the single class $\dst$.

\par
\end{document}